\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb,mathtools}
\usepackage{microtype}
\DisableLigatures{encoding = *, family = tt*}

\usepackage[
  a4paper,
  top=27mm,
  bottom=29mm,
  left=25mm,
  right=25mm,
  headheight=16pt,
  headsep=7.5mm,
  footskip=11mm,
]{geometry}

\usepackage{xcolor}
\usepackage{booktabs}
\usepackage{array,tabularx}
\usepackage{fancyhdr}
\usepackage{needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[
  font=footnotesize,
  labelfont=bf,
  labelsep=period,
  skip=7pt,
]{caption}
\usepackage[
  unicode=true,
  bookmarks=true,
  bookmarksopen=true,
  bookmarksnumbered=true,
  colorlinks=true,
]{hyperref}

\definecolor{linknavy}{HTML}{142E54}
\definecolor{subgray}{HTML}{3C424A}
\definecolor{xxzblue}{HTML}{006BA4}
\definecolor{xxzbluefill}{HTML}{DCEBF5}
\definecolor{xxzpurple}{HTML}{5B3A82}
\definecolor{xxzpurplefill}{HTML}{EEE7F5}
\definecolor{xxzorange}{HTML}{D55E00}
\definecolor{xxzamberfill}{HTML}{FBEED7}

\newcommand{\papertitle}{Vanishing DC Spin and Energy Transport with Gapless Absorption\\[0.14em]
  in the Strongly Disordered One-Dimensional XXZ Chain}
\newcommand{\pdfpapertitle}{Vanishing DC Spin and Energy Transport with Gapless Absorption in the Strongly Disordered One-Dimensional XXZ Chain}
\newcommand{\paperauthor}{Kou Misaki}
\newcommand{\affiliation}{Sakana AI, Japan}
\newcommand{\draftdate}{December 25, 2026}

\hypersetup{
  linkcolor  = linknavy,
  citecolor  = linknavy,
  urlcolor   = linknavy,
  pdftitle   = {\pdfpapertitle},
  pdfsubject = {Unconditional vanishing spin and energy DC transport, vanishing Einstein ratios, and gapless two-sided low-frequency absorption in the strongly disordered one-dimensional spin-1/2 XXZ chain},
  pdfauthor  = {\paperauthor},
}

\fancypagestyle{paperfirst}{%
  \fancyhf{}%
  \fancyfoot[C]{\footnotesize\thepage}%
}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}%
  \z@{1.25\linespacing\@plus0.35\linespacing}{0.55\linespacing}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{0.90\linespacing\@plus0.25\linespacing}{0.38\linespacing}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  \z@{0.55\linespacing\@plus0.15\linespacing}{-0.65em}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\@secnumfont}{\bfseries}
\def\@seccntformat#1{\csname the#1\endcsname.\hspace{0.55em}}
\renewcommand{\tocsection}[3]{%
  \indentlabel{\@ifnotempty{#2}{\makebox[2.1em][l]{#2.}}}#3}

\def\l@section{\@tocline{1}{0.2pt}{0pt}{0pt}{\footnotesize\linespread{1.02}\selectfont}}
\def\@starttoc#1#2{\begingroup
  \setTrue{#1}%
  \par\addvspace{0.35\baselineskip}%
  \noindent{\normalfont\normalsize\bfseries #2}\par\nopagebreak\vspace{0.20\baselineskip}%
  \makeatletter
  \@input{\jobname.#1}%
  \if@filesw
    \@xp\newwrite\csname tf@#1\endcsname
    \immediate\@xp\openout\csname tf@#1\endcsname \jobname.#1\relax
  \fi
  \global\@nobreakfalse \endgroup
  \addvspace{0.35\baselineskip}%
  \let\tableofcontents\relax
}
\makeatother
\AddToHook{cmd/section/before}{\par\Needspace{8\baselineskip}}

\numberwithin{equation}{section}
\newtheoremstyle{xxzthm}
  {8pt plus 2pt minus 1.5pt}
  {8pt plus 2pt minus 1.5pt}
  {\itshape}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\newtheoremstyle{xxzrem}
  {6pt plus 2pt minus 1.5pt}
  {6pt plus 2pt minus 1.5pt}
  {\normalfont}
  {0pt}
  {\bfseries}
  {.}
  {0.5em}
  {\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}

\theoremstyle{xxzthm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{xxzrem}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/theorem/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/proposition/before}{\par\Needspace{6\baselineskip}}
\AddToHook{env/lemma/before}{\par\Needspace{6\baselineskip}}

\renewenvironment{abstract}{%
  \par\vspace{0.48\baselineskip}%
  \begin{list}{}{%
    \setlength{\leftmargin}{8.5mm}%
    \setlength{\rightmargin}{8.5mm}%
    \setlength{\topsep}{0pt}%
    \setlength{\partopsep}{0pt}%
    \setlength{\parsep}{0pt}%
    \setlength{\itemsep}{0pt}%
    \setlength{\listparindent}{1.2em}%
  }%
  \item\relax
  \small\linespread{1.05}\selectfont
  \noindent{\bfseries Abstract.}\hspace{0.45em}\ignorespaces
}{%
  \end{list}%
  \par\vspace{0.38\baselineskip}%
}

\newcommand{\R}{\mathbb R}
\newcommand{\Nat}{\mathbb N}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}
\newcommand{\dd}{\mathrm d}
\newcommand{\Id}{I}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\sinc}{\operatorname{sinc}}
\newcommand{\km}{\operatorname{km}}
\newcommand{\lorz}{\operatorname{lor}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\cJ}{\mathcal J}

\newcommand{\Mhat}{\widehat{M}}
\newcommand{\Op}{\mathrm{Op}}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\begin{document}
\thispagestyle{paperfirst}
\pdfbookmark[1]{Title and abstract}{title}
\begin{center}
  {\bfseries\fontsize{13.4pt}{17.6pt}\selectfont\papertitle\par}
  \vspace{0.58\baselineskip}
  {\normalsize\scshape\paperauthor\par}
  \vspace{0.12\baselineskip}
  {\small\itshape\affiliation\par}
  \vspace{0.14\baselineskip}
  {\footnotesize\color{subgray}\draftdate\par}
\end{center}

\begin{abstract}
In clean one-dimensional spin-\(1/2\) XXZ chains with \(J \ne 0\), integrability sustains ballistic energy transport at every positive temperature and, in the easy-plane regime, a strictly positive reduced high-temperature spin Drude weight. Addressing the central transport question of many-body localization, we prove unconditionally for the open spin-\(1/2\) XXZ chain with independent uniform random longitudinal fields \(h_x \in [-W, W]\) that sufficiently strong disorder eliminates bulk DC spin and energy transport in the full Gibbs trace over all magnetization sectors at every finite inverse temperature (including infinite temperature \(\beta = 0\)) while preserving gapless low-frequency absorption in the exact same deterministic thermodynamic optical measure, requiring no level-spacing hypothesis, spectral-edge restriction, or boundary reservoirs. For any \(W > 0\), a single probability-one disorder event yields simultaneous thermodynamic weak convergence of the per-site symmetrized spectral and Kubo--Mori optical measures \(N_L \Rightarrow N\) and \(M_L \Rightarrow M\) for every finite \(\beta \ge 0\) and every real spin--energy current combination \(u\cJ^s + v\cJ^e\), together with all bilateral exponential moments and fixed-time integrated-current mean squares. Assuming \(J\Delta \ne 0\) and \(W \ge g\ee^{4096}\) (where \(g = \abs{J}/2 + \abs{\Delta}/4\) and \(\lambda = \log(W/g)\)), there are explicit exponents \(s > 1.99\) and \(\kappa > 0\) (approaching \(2\) and \(0\) exponentially in \(\lambda\)) such that, with the thermodynamic limit taken first, for every finite \(B \ge 0\) there exists \(C_B > 0\) obeying
\[
  \tfrac{1}{2} M([-y,y]) \le F_M(y) \le F_N(y) \le C_B\, y^s (1 - \log y)^{2+\kappa},
  \qquad
  F_\mu(y) = \int_\R \frac{y^2}{e^2 + y^2}\,\dd\mu(e),
\]
uniformly for \(\beta \in [0, B]\), \(u^2 + v^2 = 1\), and \(y \in (0, 1/2]\). Hence \(N\) and \(M\) have zero Drude weight, vanishing central band average \(\mu([-y,y])/y \to 0\), vanishing Abel DC limit, and vanishing Einstein ratios \(V_N(T)/T, V_M(T)/T \to 0\) as \(T \to \infty\). Simultaneously, rare screened resonant two-well spin-flip pairs prevent a zero-frequency optical gap on the exact same limiting measure: there exists a temperature-independent threshold \(z \in (0, 1]\) such that for every finite \(B \ge 0\) there is a constant \(c_B > 0\) for which the rescaled optical measure \(\Mhat\) (for the probe \(u\cJ^s/W + v\cJ^e/W^2\) pushed forward by \(e \mapsto e/W\)) obeys
\[
  \Mhat\bigl((x-w, x+w)\bigr) \ge c_B\, w^{1 + 32.5/\lambda}\,(x^2 + w^2)
\]
uniformly over \(\beta \in [0, B]\), \(u^2 + v^2 = 1\), \(\abs{x} \le z\), and \(w \in (0, z]\), yielding full neighborhood support \([-z, z] \subseteq \supp \Mhat\) alongside a positive-frequency Mott-type lower bound on subwindows \(0 < w \le x/4\). The proof is completely self-contained (requiring no external thermal clustering theorem), combining finite-temperature bilinear clustering, unconditional local block diagonalization, waiting-time polarizations, and a reciprocal-Lorentz detector that bootstraps the insulating upper bound against the resonant-pair lower bound; all seven public theorems are formally verified from first principles in Lean~4.36.0.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Linear-response theory relates DC transport and AC absorption in a quantum lattice system to the low-frequency behavior of its thermodynamic current spectral measure~\cite{Kubo1957,Mori1965}. In the clean one-dimensional spin-\(1/2\) XXZ chain with \(J \ne 0\), integrability makes the bulk energy current conserved on periodic rings~\cite{Zotos1997} and conserved up to boundary terms in the open chain, sustaining ballistic thermal transport at every positive temperature across both the critical and massive regimes~\cite{Klumper2002,Sakai2003}. For spin transport in the easy-plane regime, Bethe-ansatz analyses~\cite{Zotos1999} and quasilocal conserved charges yield rigorous strictly positive lower bounds on the reduced high-temperature spin Drude weight on a dense set of commensurate anisotropies~\cite{Prosen2011,ProsenIlievski2013}, with ballistic spin transport expected throughout the easy-plane phase~\cite{Bertini2021}. Introducing quenched random fields generically breaks translation invariance and integrability: while in the non-interacting limit \(\Delta = 0\) Anderson localization~\cite{Anderson1958} implies disorder-averaged dynamical localization of the random-field XX chain~\cite{Hamza2012}, rare resonant pairs of localized orbitals still absorb radiation down to arbitrarily low frequencies, producing Mott's predicted gapless AC conductivity \(\sigma(\omega) \sim \omega^2 (\log(1/\omega))^2\) in one dimension~\cite{Mott1968,Kirsch2003}.

In interacting disordered spin chains, whether strong static disorder eliminates finite-temperature DC transport in the thermodynamic limit, and whether vanishing DC response reflects a zero-frequency optical gap or coexists with gapless low-frequency absorption, has been a central question since the many-body localization (MBL) proposals of Gornyi, Mirlin, and Polyakov~\cite{Gornyi2005} and Basko, Aleiner, and Altshuler~\cite{Basko2006}, and the numerical studies of disordered interacting fermions and random-field spin chains by Oganesyan, Pal, and Huse~\cite{Oganesyan2007,Pal2010}. While phenomenological local integrals of motion (l-bits)~\cite{Serbyn2013,Huse2014} and low-frequency resonant-pair analyses~\cite{Gopalakrishnan2015} predict an insulating yet gapless AC response, rigorous proofs in the full infinite-temperature or finite-temperature Gibbs ensemble face two notorious obstacles: controlling small energy denominators without assuming unproven level-attraction bounds (as in Imbrie's iterative diagonalization~\cite{Imbrie2016}), and handling rare thermal inclusions that challenge infinite-volume full MBL~\cite{DeRoeck2017,Abanin2019}.

We address this question directly for the open one-dimensional spin-\(1/2\) XXZ chain on sites \(\{0, 1, \dots, L-1\}\) with Hamiltonian
\begin{equation}\label{eq:intro-H}
  H_L = \sum_{x=0}^{L-2} \Bigl[J\bigl(S_x^x S_{x+1}^x + S_x^y S_{x+1}^y\bigr)
    + \Delta S_x^z S_{x+1}^z\Bigr]
    + \sum_{x=0}^{L-1} h_x S_x^z,
\end{equation}
where the random longitudinal fields \(h_x\) (\(x \in \Nat\)) are independent and uniformly distributed on \([-W, W]\), and the expectation is taken in the full Gibbs state over all \(2^L\) spin configurations (all magnetization sectors, reducing to the normalized trace at infinite temperature \(\beta = 0\)). For any real linear combination \(Q_x(u,v)\) of site spin density \(S_x^z\) (coefficient \(u\)) and local energy density (coefficient \(v\), splitting each nearest-neighbor bond equally between its endpoints), the physical Hermitian total current is \(\cJ_L(u,v) = \ii A\), where \(A = \sum_{k=1}^{L} [H_L, \sum_{x=0}^{k-1} Q_x(u,v)]\) is real skew-symmetric.

Our main result proves unconditionally, with the thermodynamic limit \(L \to \infty\) always taken first, that for \(J\Delta \ne 0\) and sufficiently strong disorder \(W \ge g\ee^{4096}\) (\(g := \abs{J}/2 + \abs{\Delta}/4\)):
\begin{enumerate}
  \item a single probability-one disorder event yields deterministic limiting spectral and Kubo--Mori optical measures \(N(\beta, u, v)\) and \(M(\beta, u, v)\) simultaneously for all finite \(\beta \ge 0\) and all \((u,v) \in \R^2\);
  \item uniformly for \(\beta \in [0, B]\) and unit directions \(u^2 + v^2 = 1\), both \(N\) and \(M\) satisfy the low-frequency Lorentz upper bound \(F_N(y) \le C_B y^s (1 - \log y)^{2+\kappa}\) with explicit exponent \(s > 1.99\), forcing zero Drude weight, vanishing central band average, vanishing Abel DC limit, and vanishing long-time Einstein ratios \(V_N(T)/T, V_M(T)/T \to 0\); and
  \item the exact same deterministic limiting optical measure, evaluated on the rescaled spin--energy probe \(u\cJ^s/W + v\cJ^e/W^2\) and frequency \(e/W\), assigns strictly positive power-law mass to every open interval \((x-w, x+w)\) with \(\abs{x} \le z\) and \(0 < w \le z\), uniformly across \(\beta \in [0, B]\) and all unit directions \(u^2 + v^2 = 1\).
\end{enumerate}
In particular, vanishing bulk spin and energy transport in~\eqref{eq:intro-H} is genuinely dynamical and disorder-driven rather than the artifact of a zero-frequency optical gap: the optical spectrum remains gapless on \([-z, z]\), with origin-centered window masses bounded asymptotically between an insulating \(O(w^{1.99+})\) ceiling and a gapless \(\Omega(w^{3+32.5/\lambda})\) floor (Figure~\ref{fig:overview}).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.96cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\begin{scope}
  \clip (1.45,1.05) rectangle (7.95,5.85);

  \fill[xxzbluefill]
    (1.45,3.051) -- (6.65,5.450) -- (6.65,4.700) -- (1.45,1.090) -- cycle;

  \draw[subgray,densely dotted,line width=0.65pt] (6.65,1.05) -- (6.65,5.85);

  \draw[xxzorange,dashed,line width=0.85pt] (1.45,4.450) -- (6.65,5.650);

  \draw[xxzblue,line width=1.15pt] (1.45,3.051) -- (6.65,5.450);
  \foreach \px/\py in {2.15/3.374, 3.45/3.974, 4.75/4.573, 6.05/5.173} {
    \fill[xxzblue] (\px,\py) circle (1.5pt);
  }

  \draw[xxzpurple,line width=1.15pt] (1.45,1.090) -- (6.65,4.700);
  \foreach \px/\py in {2.15/1.576, 3.45/2.478, 4.75/3.381, 6.05/4.283} {
    \fill[white] (\px-0.055,\py-0.055) rectangle (\px+0.055,\py+0.055);
    \draw[xxzpurple,line width=0.7pt] (\px-0.055,\py-0.055) rectangle (\px+0.055,\py+0.055);
  }

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (1.62,5.68) {(a)};

  \node[anchor=west,font=\fontsize{6.4pt}{7.2pt}\selectfont,text=xxzblue,rotate=25.2] at (2.40,3.24)
    {Asymptotic \(\Mhat((-w,w))\) bounds};
  \node[anchor=north west,font=\scriptsize,text=subgray] at (6.72,5.66) {\(w = z\)};
  \node[anchor=center,font=\fontsize{5.4pt}{6.4pt}\selectfont,text=subgray,align=center] at (7.30,3.25)
    {Outside\\stated\\range\\\(w > z\)};

  \draw[xxzorange,dashed,line width=0.85pt] (3.47,2.20) -- (3.91,2.20);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzorange] at (3.96,2.20)
    {DC ref.\ \(\propto w^1\)};

  \draw[xxzblue,line width=1.1pt] (3.47,1.74) -- (3.91,1.74);
  \fill[xxzblue] (3.69,1.74) circle (1.35pt);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzblue] at (3.96,1.74)
    {Upper slope \(s > 1.99\)};

  \draw[xxzpurple,line width=1.1pt] (3.47,1.28) -- (3.91,1.28);
  \fill[white] (3.635,1.225) rectangle (3.745,1.335);
  \draw[xxzpurple,line width=0.65pt] (3.635,1.225) rectangle (3.745,1.335);
  \node[anchor=west,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzpurple] at (3.96,1.28)
    {Lower \(w^{3 + 32.5/\lambda}\)};
\end{scope}

\draw[black,line width=0.7pt] (1.45,1.05) rectangle (7.95,5.85);
\foreach \k/\lbl in {0/{10^{-4}}, 1/{10^{-3}}, 2/{10^{-2}}, 3/{10^{-1}}, 4/{1}, 5/{10}} {
  \pgfmathsetmacro{\tx}{1.45 + \k*1.30}
  \draw[black,line width=0.55pt] (\tx,1.05) -- (\tx,1.16);
  \draw[black,line width=0.55pt] (\tx,5.85) -- (\tx,5.74);
  \node[below=2pt,font=\scriptsize] at (\tx,1.05) {\(\lbl\)};
}
\foreach \k in {0.5, 1.5, 2.5, 3.5, 4.5} {
  \pgfmathsetmacro{\tx}{1.45 + \k*1.30}
  \draw[black,line width=0.45pt] (\tx,1.05) -- (\tx,1.11);
  \draw[black,line width=0.45pt] (\tx,5.85) -- (\tx,5.79);
}
\foreach \k in {0, 4, 8, 12, 16} {
  \pgfmathsetmacro{\ty}{1.05 + \k*0.30}
  \draw[black,line width=0.55pt] (1.45,\ty) -- (1.56,\ty);
  \draw[black,line width=0.55pt] (7.95,\ty) -- (7.84,\ty);
}
\foreach \k in {2, 6, 10, 14} {
  \pgfmathsetmacro{\ty}{1.05 + \k*0.30}
  \draw[black,line width=0.45pt] (1.45,\ty) -- (1.51,\ty);
  \draw[black,line width=0.45pt] (7.95,\ty) -- (7.89,\ty);
}
\node[left=2pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=subgray] at (1.45,1.15) {low};
\node[left=2pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=subgray] at (1.45,5.75) {high};
\node[font=\footnotesize] at (4.70,0.40) {Scaled half-width \(w/z\) (log scale)};
\node[rotate=90,font=\footnotesize] at (0.48,3.45) {Window mass \(\Mhat((-w,w))\) (log scale)};

\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (8.55,5.82) {(b)};

\node[anchor=west,font=\scriptsize\bfseries,text=xxzblue] at (9.10,5.69)
  {Upper bound: block tiling and waiting times};

\draw[subgray!70,line width=0.7pt] (8.70,4.35) -- (15.50,4.35);

\fill[xxzbluefill] (8.77,3.96) rectangle (10.27,4.76);
\draw[xxzblue,line width=0.6pt] (8.77,3.96) rectangle (10.27,4.76);
\draw[xxzblue,densely dashed,line width=0.75pt] (9.52,3.84) -- (9.52,4.88);
\node[below=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzblue] at (9.52,3.84) {\(B_{k_0}\)};
\node[above=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzblue] at (9.52,4.88) {Good (\(U_0\))};

\draw[xxzorange,dashed,line width=0.65pt] (10.43,3.96) rectangle (11.93,4.76);
\node[above=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzorange] at (11.18,4.88) {Bad};

\draw[xxzorange,dashed,line width=0.65pt] (12.09,3.96) rectangle (13.59,4.76);
\node[above=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzorange] at (12.84,4.88) {Bad};

\fill[xxzbluefill] (13.75,3.96) rectangle (15.25,4.76);
\draw[xxzblue,line width=0.6pt] (13.75,3.96) rectangle (15.25,4.76);
\draw[xxzblue,densely dashed,line width=0.75pt] (14.50,3.84) -- (14.50,4.88);
\node[below=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzblue] at (14.50,3.84) {\(B_{k_3}\)};
\node[above=1pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzblue] at (14.50,4.88) {Good (\(U_3\))};

\foreach \sx in {8.97,9.33,9.71,10.07, 13.95,14.31,14.69,15.05} {
  \fill[xxzblue] (\sx,4.35) circle (1.65pt);
}
\foreach \sx in {10.63,10.99,11.37,11.73, 12.29,12.65,13.03,13.39} {
  \fill[white] (\sx,4.35) circle (1.65pt);
  \draw[xxzorange,line width=0.65pt] (\sx,4.35) circle (1.65pt);
}

\draw[xxzorange,line width=0.65pt] (10.48,3.88) -- (10.48,3.80) -- (13.54,3.80) -- (13.54,3.88);
\draw[xxzorange,->,line width=0.75pt]
  (12.01,3.80) .. controls (11.55,3.50) and (10.35,3.50) .. (9.68,3.72);
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (12.10,3.34)
  {Cut weight \(D_0 = T_1 = 3\) carried to preceding good cut};

\draw[subgray!30,line width=0.45pt] (8.65,3.02) -- (15.55,3.02);

\node[anchor=west,font=\scriptsize\bfseries,text=xxzpurple] at (9.10,2.78)
  {Lower bound: screened resonant two-well block};

\fill[xxzbluefill] (8.88,1.20) rectangle (10.36,2.14);
\fill[xxzpurplefill] (10.36,1.20) rectangle (13.84,2.14);
\fill[xxzbluefill] (13.84,1.20) rectangle (15.32,2.14);
\draw[subgray!55,line width=0.5pt] (8.66,1.20) rectangle (15.54,2.14);
\draw[subgray!45,line width=0.45pt] (8.88,1.20) -- (8.88,2.14);
\draw[subgray!45,line width=0.45pt] (15.32,1.20) -- (15.32,2.14);

\node[above=2pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=xxzblue] at (9.62,2.14) {Screen \(L\)};
\node[above=2pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=xxzpurple] at (12.10,2.14) {Separation \(d\)};
\node[above=2pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=xxzblue] at (14.58,2.14) {Screen \(R\)};

\draw[subgray!55,densely dotted,line width=0.55pt] (8.66,1.68) -- (15.54,1.68);
\node[right=1pt,font=\fontsize{6pt}{6.8pt}\selectfont,text=subgray] at (15.54,1.68) {\(0\)};

\foreach \sx/\ht in {8.77/0.27,
                     9.02/0.30, 9.32/0.22, 9.62/0.36, 9.92/0.20, 10.20/0.32,
                     11.20/0.28, 11.56/0.34, 11.92/0.22, 12.28/0.33, 12.64/0.26, 13.00/0.31,
                     14.00/0.30, 14.30/0.22, 14.60/0.36, 14.90/0.26, 15.18/0.32,
                     15.43/0.29} {
  \draw[subgray!75,line width=1.05pt] (\sx,1.68) -- (\sx,{1.68+\ht});
  \fill[subgray!75] (\sx,{1.68+\ht}) circle (1.05pt);
}

\draw[xxzorange,line width=1.5pt] (10.72,1.68) -- (10.72,1.28);
\fill[xxzorange] (10.72,1.28) circle (1.85pt);
\node[below=1.5pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzorange] at (10.72,1.20) {\(l\)};

\draw[xxzorange,line width=1.5pt] (13.48,1.68) -- (13.48,1.32);
\fill[xxzorange] (13.48,1.32) circle (1.85pt);
\node[below=1.5pt,font=\fontsize{6.2pt}{7pt}\selectfont,text=xxzorange] at (13.48,1.20) {\(r\)};

\draw[xxzpurple,<->,line width=0.8pt]
  (10.88,1.35) .. controls (11.60,1.52) and (12.60,1.52) .. (13.32,1.38);
\node[below=1pt,font=\fontsize{6.1pt}{7pt}\selectfont,text=xxzpurple] at (12.10,1.22)
  {Doublet \(\Delta E \approx W x\)};

\node[anchor=north,font=\fontsize{6.1pt}{7pt}\selectfont,text=subgray] at (12.10,0.72)
  {Fields \(h_x \in [-W, W]\); background \(h_x \ge W/20\)};
\end{tikzpicture}
\caption{Coexistence of vanishing DC transport and gapless low-frequency absorption in the strongly disordered one-dimensional spin-\(1/2\) XXZ chain~\eqref{eq:intro-H}.
\textbf{(a)} Schematic log--log plot of the asymptotic power-law bounds on the rescaled origin-centered optical window mass \(\Mhat((-w,w))\) as a function of \(w/z\), with pure power-law slopes \(s > 1.99\) and \(3 + 32.5/\lambda\) drawn to scale near \(\lambda = 4096\) (each major vertical tick marks four decades; prefactors and the logarithmic factor \((1-\log(Ww))^{2+\kappa}\) are omitted for clarity). On \((0, z]\) (shaded), Theorem~\ref{thm:main} bounds \(\Mhat((-w,w))\) above by \(O(w^s(1-\log(Ww))^{2+\kappa})\) (asymptotically below the dashed diffusive reference \(\propto w^1\) as \(w \downarrow 0\), enforcing zero DC transport) and below by \(\Omega(w^{3+32.5/\lambda})\); the region \(w > z\) lies outside the stated two-sided range.
\textbf{(b)} The two complementary microscopic mechanisms proved on the same deterministic limiting measure: top, disjoint \(m\)-blocks with local diagonalizing rotations \(U_i\) and midpoint cut correctors \(B_{k_i}\), concentrating bad-block waiting weight \(D_0 = T_1 = 3\) onto the preceding good cut \(k_0\) (Sections~\ref{sec:diag}--\ref{sec:upper}); bottom, rare resonant two-well blocks (\(h_l, h_r \approx -W\)) separated by distance \(d\) inside a positive-field background \(h_x \ge W/20\) (including single-site end buffers) screened by two independently diagonalized flanking blocks (Section~\ref{sec:absorption}).}
\label{fig:overview}
\end{figure}

\subsection{Main theorems}\label{subsec:main-results}

Fix \(L \in \Nat\) and write \(\Omega_L = \{0,1\}^L\) for the computational \(S^z\)-basis of the open chain \(\{0, 1, \dots, L-1\}\) (identifying \(1 \leftrightarrow +1/2\) and \(0 \leftrightarrow -1/2\)) and \(\Op(L) = \R^{\Omega_L \times \Omega_L}\) for the algebra of real \(2^L \times 2^L\) matrices equipped with the \(\ell^2\) operator norm \(\norm{\cdot}\). On each site \(x \in \{0,\dots,L-1\}\), \(S_x^z\) is the diagonal matrix with entry \(\pm 1/2\). Across cut \(k \in \{1, \dots, L-1\}\), the nearest-neighbor XXZ bond operator is
\begin{equation}\label{eq:intro-bond}
  h_{k-1,k} = \frac{J}{2}\,\mathrm{swap}_{k-1,k} + (\Delta - J) S_{k-1}^z S_k^z - \frac{J}{4}\,\Id
  = J\bigl(S_{k-1}^x S_k^x + S_{k-1}^y S_k^y\bigr) + \Delta S_{k-1}^z S_k^z,
\end{equation}
extended by \(h_{k-1,k} = 0\) for \(k = 0\) and \(k \ge L\). The open-chain Hamiltonian \(H_L = \sum_{x=0}^{L-1} (h_x S_x^z + h_{x-1,x})\) is real symmetric; let \(U_L \in \Op(L)\) be a real orthogonal matrix diagonalizing \(H_L = U_L \operatorname{diag}(E_i) U_L^\top\), and write \(\widetilde{X} = U_L^\top X U_L\). At inverse temperature \(\beta \ge 0\), the full Gibbs weights over all magnetization sectors are \(p_i = \ee^{-\beta E_i} / \sum_j \ee^{-\beta E_j}\), reducing to \(2^{-L}\) at \(\beta = 0\).

For real probe weights \((u, v) \in \R^2\), define the site spin--energy density
\begin{equation}\label{eq:intro-density}
  Q_x(u,v) = u S_x^z + v\Bigl(h_x S_x^z + \tfrac{1}{2}\bigl(h_{x-1,x} + h_{x,x+1}\bigr)\Bigr),
  \qquad 0 \le x < L,
\end{equation}
so that \(\sum_{x=0}^{L-1} Q_x(u,v) = u M_L^z + v H_L\) with total magnetization \(M_L^z = \sum_{x=0}^{L-1} S_x^z\). Writing \([X, Y] = XY - YX\), the real skew-symmetric current across cut \(k \in \{0, \dots, L\}\) and the total current are
\begin{equation}\label{eq:intro-currents}
  A_k = \Bigl[H_L,\, \sum_{x=0}^{k-1} Q_x(u,v)\Bigr],
  \qquad
  A = \sum_{k=1}^{L} A_k,
\end{equation}
whose physical Hermitian counterparts are \(\ii A_k\) and \(\cJ_L(u,v) = \ii A\) (noting that \(\frac{\dd}{\dd t} \sum_{x<k} Q_x(t) = \ii[H_L, \sum_{x<k} Q_x(t)] = \ii A_k(t)\)). The per-site symmetrized spectral measure \(N_L = N_L(J,\Delta,h,\beta,u,v)\) and Kubo--Mori optical measure \(M_L = M_L(J,\Delta,h,\beta,u,v)\) are the finite Borel measures on \(\R\) given for \(L \ge 1\) by
\begin{equation}\label{eq:intro-measures}
  N_L = \frac{1}{L}\sum_{i,j \in \Omega_L} \frac{p_i + p_j}{2}\,\widetilde{A}_{ij}^2\,\delta_{E_i - E_j},
  \qquad
  \dd M_L(e) = \km(\beta, e)\,\dd N_L(e),
\end{equation}
and set identically to \(0\) on the empty chain \(L = 0\), where \(\km(\beta, e) := \tanh(\beta e/2)/(\beta e/2)\) for \(\beta e \ne 0\) and \(\km(\beta, e) := 1\) for \(\beta e = 0\). Omitting the trivial prefactor \(\beta\) from the Kubo--Mori weight keeps \(M_L\) nontrivial at \(\beta = 0\), where \(M_L = N_L\). For any finite Borel measure \(\mu\) on \(\R\), we define its Lorentz transform and time-integrated spread functional by
\begin{equation}\label{eq:intro-functionals}
  F_\mu(y) = \int_\R \frac{y^2}{e^2 + y^2}\,\dd\mu(e) \quad (y > 0),
  \qquad
  V_\mu(T) = \int_\R \bigl(T \sinc(T e / 2)\bigr)^2\,\dd\mu(e) \quad (T \in \R),
\end{equation}
where \(\sinc(r) = (\sin r)/r\) for \(r \ne 0\) and \(\sinc(0) = 1\). We say that \(\mu\) is \emph{insulating} if
\begin{equation}\label{eq:intro-insulating}
  \mu(\{0\}) = 0,
  \qquad
  \lim_{y \downarrow 0} \frac{\mu([-y,y])}{y} = 0,
  \qquad
  \lim_{y \downarrow 0} \int_\R \frac{y}{e^2 + y^2}\,\dd\mu(e) = 0.
\end{equation}
For \(W > 0\), let \(\Prob_W\) denote the product probability measure on \(\R^\Nat\) under which the fields \((h_x)_{x \in \Nat}\) are independent and uniformly distributed on \([-W, W]\). Weak convergence \(\mu_L \Rightarrow \mu\) of finite measures means \(\int f\,\dd\mu_L \to \int f\,\dd\mu\) for every bounded continuous \(f : \R \to \R\).

To formulate the low-frequency upper bound, define the coupling scale and disorder parameters
\begin{equation}\label{eq:intro-params}
  g = \frac{\abs{J}}{2} + \frac{\abs{\Delta}}{4},
  \quad
  \lambda = \log\!\left(\frac{W}{g}\right),
  \quad
  a = \ee^{-\lambda/512},
  \quad
  b = \frac{7\lambda}{16},
  \quad
  \kappa = \frac{2a}{a+b},
  \quad
  s = 2 - 2\kappa.
\end{equation}
For the rescaled frequency-unit optical measure, given a family \(N(\beta, u, v)\), define for \(W > 0\) the pushforward
\begin{equation}\label{eq:intro-scaled}
  \Mhat(\beta, u, v) = \bigl(e \mapsto e/W\bigr)_{\#}\, M(\beta, u/W, v/W^2),
  \qquad
  M(\beta, u', v') = \km(\beta, \cdot)\, N(\beta, u', v').
\end{equation}
Here \((u/W, v/W^2)\) renders the rescaled current \(\cJ_L(u/W, v/W^2)\) dimensionless with respect to \(H_L / W\), while \(\beta\) remains in physical units (so the dimensionless inverse temperature is \(\beta W\)). Finally, for every \(L \ge 1\) and real \(T \in \R\), define the per-site Gibbs mean square of the time-integrated physical Hermitian current (with \(\mathcal{A}_0(T) := 0\)):
\begin{equation}\label{eq:intro-accumulated}
  \mathcal{A}_L(T) = \frac{1}{L} \sum_{i \in \Omega_L} p_i \sum_{j \in \Omega_L}
    \left\lvert \int_0^T \ee^{\ii (E_i - E_j) t}\,\bigl(\ii \widetilde{A}_{ij}\bigr)\,\dd t \right\rvert^2
  = \frac{1}{L}\,\Bigl\langle \Bigl(\int_0^T \cJ_L(t)\,\dd t\Bigr)^2 \Bigr\rangle_\beta.
\end{equation}

\begin{theorem}[Vanishing bulk transport and gapless absorption]\label{thm:main}
Let \(J, \Delta, W \in \R\) satisfy \(J\Delta \ne 0\) and \(W \ge g\ee^{4096}\), with \(g, \lambda, a, b, \kappa, s\) as in~\eqref{eq:intro-params}. Then \(W > 0\), \(s > 199/100\), and there exists a deterministic family of finite Borel measures \(N(\beta, u, v)\) (\(\beta \ge 0\), \(u, v \in \R\)), with optical measures \(M(\beta, u, v) = \km(\beta, \cdot)\,N(\beta, u, v)\) and rescaled measures \(\Mhat(\beta, u, v)\) as in~\eqref{eq:intro-scaled}, satisfying all of the following simultaneously:
\begin{enumerate}
  \item \emph{Common probability-one thermodynamic limit.} On a single \(\Prob_W\)-probability-one event of disorder realizations \(h\), simultaneously for every finite \(\beta \ge 0\) and every \((u, v) \in \R^2\):
  \begin{enumerate}
    \item \(N_L \Rightarrow N(\beta, u, v)\), \(M_L \Rightarrow M(\beta, u, v)\), and \((e \mapsto e/W)_{\#} M_L(\beta, u/W, v/W^2) \Rightarrow \Mhat(\beta, u, v)\) as \(L \to \infty\);
    \item for every \(T \in \R\), \(\mathcal{A}_L(T) \to V_{N(\beta,u,v)}(T)\) and \(V_{M_L}(T) \to V_{M(\beta,u,v)}(T)\) as \(L \to \infty\);
    \item for every \(t \in \R\), \(\ee^{t e}\) is integrable against \(N(\beta, u, v)\) and \(\int_\R \ee^{t e}\,\dd N_L(e) \to \int_\R \ee^{t e}\,\dd N(\beta, u, v)\) as \(L \to \infty\).
  \end{enumerate}
  \item \emph{Temperature-uniform low-frequency upper bound and insulation.} For every finite \(B \ge 0\), there exists \(C_B > 0\) such that for all \(\beta \in [0, B]\), all unit directions \(u^2 + v^2 = 1\), and all \(y \in (0, 1/2]\),
  \begin{equation}\label{eq:main-upper}
    \tfrac{1}{2}\,M([-y, y]) \le F_M(y) \le F_N(y) \le C_B\, y^s (1 - \log y)^{2+\kappa}.
  \end{equation}
  In particular, both \(N(\beta, u, v)\) and \(M(\beta, u, v)\) are insulating in the sense of~\eqref{eq:intro-insulating}.
  \item \emph{Vanishing Einstein ratios.} For every \(\beta \ge 0\) and every unit direction \(u^2 + v^2 = 1\),
  \begin{equation}\label{eq:main-einstein}
    V_M(T) \le V_N(T) \le 5 T^2 F_N(1/T) \quad (\forall\, T > 0),
    \qquad
    \lim_{T \to \infty} \frac{V_N(T)}{T} = \lim_{T \to \infty} \frac{V_M(T)}{T} = 0.
  \end{equation}
  \item \emph{Positive-frequency resonant-pair lower bound.} There exists \(x_0 > 0\) (independent of \(\beta\)) such that for every \(\beta \ge 0\) there exists \(c_\beta > 0\) obeying, for all \(u^2 + v^2 = 1\), all \(x \in (0, x_0)\), and all \(w \in (0, x/4]\),
  \begin{equation}\label{eq:main-mott}
    \Mhat\bigl((x-w, x+w)\bigr) \ge c_\beta\, w^{1 + 33/\lambda}\, x^{2 + 2/\lambda}\, \bigl(\log(1/x)\bigr)^2.
  \end{equation}
  \item \emph{Temperature-uniform two-sided absorption and full neighborhood support.} There exists a temperature-independent threshold \(z \in (0, 1]\) such that for every finite \(B \ge 0\) there exists \(c_B > 0\) satisfying, uniformly for all \(\beta \in [0, B]\) and all \(u^2 + v^2 = 1\), that \(\Mhat = \Mhat(\beta, u, v)\) is insulating, \([-z, z] \subseteq \supp \Mhat\), and for all \(x \in [-z, z]\) and all \(w \in (0, z]\) (including windows crossing zero),
  \begin{equation}\label{eq:main-gapless}
    \Mhat\bigl((x-w, x+w)\bigr) \ge c_B\, w^{1 + 32.5/\lambda}\, (x^2 + w^2).
  \end{equation}
\end{enumerate}
\end{theorem}

Three structural pillars of the proof hold without strong disorder (and even without requiring \(J\Delta \ne 0\)). Writing \(\langle X \rangle_\beta = \sum_i p_i \widetilde{X}_{ii}\) and defining the centered symmetrized Gibbs variance of any real matrix \(X \in \Op(L)\) by
\begin{equation}\label{eq:intro-variance}
  \Var_\beta(X) = \sum_{i,j \in \Omega_L} \frac{p_i + p_j}{2}\,\bigl(\widetilde{X}_{ij} - \delta_{ij}\langle X \rangle_\beta\bigr)^2,
\end{equation}
we summarize these three pillars below.

\begin{theorem}[Common thermodynamic limit for all \(W > 0\)]\label{thm:thermo}
For all \(J, \Delta \in \R\) and every \(W > 0\), there exists a deterministic family of finite Borel measures \(N(\beta, u, v)\) such that on a single \(\Prob_W\)-probability-one disorder event, simultaneously for all finite \(\beta \ge 0\) and all \((u, v) \in \R^2\), \(N_L \Rightarrow N(\beta, u, v)\), \(M_L \Rightarrow M(\beta, u, v)\), \(\ee^{te}\) is \(N(\beta,u,v)\)-integrable for all \(t \in \R\), and \(\int_\R \ee^{te}\,\dd N_L(e) \to \int_\R \ee^{te}\,\dd N(\beta,u,v)\) for all \(t \in \R\).
\end{theorem}

\begin{theorem}[Finite-volume continuity and variational bounds]\label{thm:finite}
For every \(L \in \Nat\), \(J, \Delta, \beta, u, v \in \R\), \(h : \Nat \to \R\), \(P \in \Op(L)\), \(y > 0\), and \(T \in \R\):
\begin{enumerate}
  \item the boundary current vanishes: \(A_L = 0\);
  \item the total current satisfies the polarization identity \(A = -\bigl[H_L,\, \sum_{x=0}^{L-1} x Q_x(u,v)\bigr]\);
  \item the Lorentz transform obeys the centered variational upper bound (with both sides equal to \(0\) when \(L = 0\))
  \begin{equation}\label{eq:finite-var}
    F_{N_L}(y) \le \frac{\Var_\beta\bigl(A - [H_L, P]\bigr) + y^2 \Var_\beta(P)}{L};
  \end{equation}
  \item the per-site time-integrated Hermitian current fluctuation satisfies \(\mathcal{A}_L(T) = V_{N_L}(T)\).
\end{enumerate}
\end{theorem}

\begin{theorem}[Temperature-uniform block variance bound]\label{thm:thermal-var}
For all \(J, \Delta \in \R\), \(W \ge 0\), and \(B \ge 0\), there exists a constant \(D > 0\) depending only on \((J, \Delta, W, B)\) such that for every field sequence \(h\) with \(\sup_x \abs{h_x} \le W\), every \(\beta \in [0, B]\), every \(L, m, n \in \Nat\) with \(m > 0\), and any operators \(A_0, \dots, A_{n-1} \in \Op(L)\) where each \(A_i\) acts nontrivially only on the enlarged block \(S_i = \{x \in \Nat : im \le x+1 \text{ and } x \le im + m\}\) (and as the identity tensor factor outside \(S_i\)),
\begin{equation}\label{eq:thermal-var}
  \Var_\beta\!\Bigl(\sum_{i=0}^{n-1} A_i\Bigr) \le D \sum_{i=0}^{n-1} \norm{A_i}^2.
\end{equation}
\end{theorem}

\begin{remark}[Order of limits and immediate corollaries]\label{rem:corollaries}
Throughout Theorem~\ref{thm:main}, the thermodynamic limit \(L \to \infty\) is taken first at fixed \((J, \Delta, W, \beta, u, v)\), before sending \(y \downarrow 0\) or \(T \to \infty\). Setting \(x = 0\) in~\eqref{eq:main-gapless} gives the origin-centered lower bound \(\Mhat((-w,w)) \ge c_B\, w^{3 + 32.5/\lambda}\) for all \(w \in (0, z]\); hence for any prescribed \(\delta > 0\), taking \(\log(W/g) \ge \max(4096, 32.5/\delta)\) yields \(\Mhat((-w,w)) \ge c_B\, w^{3+\delta}\). Specializing to \((u,v) = (1,0)\) and \((0,1)\) immediately yields insulating behavior and vanishing Einstein ratios for pure spin and pure energy currents simultaneously at every finite \(\beta \ge 0\).
\end{remark}

\subsection{Relation to earlier work}\label{subsec:background}

In disordered interacting spin chains, numerical studies of finite random-field XXZ models have examined spin and thermal conductivities~\cite{Karahalios2009} as well as the low-frequency spin response across the putative MBL transition~\cite{Steinigeweg2016}, complementing optical-lattice experiments reporting persistent density-wave imbalance in quasiperiodic interacting fermions~\cite{Schreiber2015}. On the mathematical side for non-interacting disordered lattices, Kirsch, Lenoble, and Pastur~\cite{Kirsch2003} derived Mott's resonant-pair law within a dilute-well expansion; Klein, Lenoble, and M\"uller~\cite[Theorem~2.3]{Klein2007} proved an \(O(\nu^2 (\log(1/\nu))^{d+2})\) upper bound on the zero-temperature in-phase conductivity averaged over \([0, \nu]\) in the regime of complete localization; and Klein and M\"uller formulated linear-response conductivity directly as a spectral measure at arbitrary Fermi energies~\cite{Klein2008,Klein2015} without assuming pointwise densities.

For interacting disordered chains, rigorous results have proceeded along several complementary directions. Imbrie~\cite{Imbrie2016} constructed quasi-local integrals of motion in a disordered Ising-type chain under a limited level-attraction (LLA) assumption; for the random easy-axis XXZ chain, Elgart and Klein obtained finite-volume fractional-moment bounds~\cite{Elgart2024} and infinite-volume spectral, eigenstate, and weak dynamical localization~\cite{Elgart2026} on fixed intervals near the bottom of the spectrum; and De Roeck, Huveneers, Meeus, and Pro\'sniak~\cite{DeRoeck2023} unconditionally proved superpolynomial quasi-conservation times in \(W\) (quasi-localization). Motivated in part by rare insulating regions proposed to drive subdiffusion near the MBL transition~\cite{Agarwal2015}, De Roeck, Huveneers, and Olla~\cite{DeRoeck2020} proved sublinear growth of the per-site integrated particle-current variance in a disordered fermion chain with sparse interactions. Most closely related methodologically is the preprint of De Roeck, Giacomin, Huveneers, and Pro\'sniak~\cite{DeRoeck2025}, which uses finite-box diagonalization to show that the heat conductance of strongly disordered interacting chains coupled to boundary reservoirs decays faster than \(1/L\).

Theorem~\ref{thm:main} differs from and complements these results in four respects:
\begin{enumerate}
  \item \emph{Unconditional full-trace bulk transport for both spin and energy.} Working in the full Gibbs trace at arbitrary finite \(\beta \ge 0\) (including \(\beta = 0\)) without any LLA hypothesis, spectral-edge restriction, or bath assumption, we treat every real spin--energy combination \(u\cJ^s + v\cJ^e\) uniformly on the unit circle \(u^2 + v^2 = 1\).
  \item \emph{Single deterministic thermodynamic limit first.} Rather than bounding only finite-chain conductances or subsequential limits, we construct a single probability-one event on which \(N_L\), \(M_L\), \(\Mhat_L\), all bilateral exponential moments, and all fixed-time integrated-current fluctuations converge simultaneously for every \(\beta \ge 0\) and \((u,v) \in \R^2\), and establish vanishing Drude, band, Abel, and Einstein limits in the thermodynamic-limit-first order.
  \item \emph{Gapless absorption on the exact same optical measure.} Combining the already proved Lorentz upper bound with a reciprocal-Lorentz spectral detector and screened resonant two-well pairs yields temperature-uniform two-sided interval lower bounds and \([-z, z] \subseteq \supp \Mhat\) on the exact same limiting measure, ruling out any trivial zero-frequency optical-gap explanation for vanishing DC transport.
  \item \emph{Complete first-principles formalization.} All proofs, including finite-temperature clustering (bypassing external Araki-type theorems~\cite{Araki1969}), finite-box diagonalization, waiting-time polarizations, and resonant-pair absorption, are self-contained and machine-checked in Lean~4.36.0 (Appendix~\ref{app:verification}).
\end{enumerate}

\subsection{Organization and scope}\label{subsec:org}

The remainder of the paper mirrors the seven-stage architecture of the proof. Section~\ref{sec:model} establishes the finite-volume continuity identities, centered variational Lorentz bound, and time-integrated current identity (Theorem~\ref{thm:finite}). Section~\ref{sec:thermal} proves finite-temperature Gibbs clustering without partial traces (Theorem~\ref{thm:thermal-var}) and constructs the common probability-one thermodynamic limit via bilateral Laplace transforms and compact uniform strong laws (Theorem~\ref{thm:thermo}). Section~\ref{sec:diag} executes the unconditional frequency-ordered local diagonalization with tree-coded resonance avoidance on isolated blocks. Section~\ref{sec:upper} builds waiting-time trial polarizations to prove the low-frequency Lorentz upper bound, insulating criteria, and vanishing Einstein ratios (Theorem~\ref{thm:main}(2)--(3)). Section~\ref{sec:absorption} constructs the reciprocal-Lorentz detector and screened two-well resonant doublets to prove the Mott-type and temperature-uniform two-sided absorption lower bounds and full support on \([-z, z]\) (Theorem~\ref{thm:main}(4)--(5)), completing Theorem~\ref{thm:main}. Section~\ref{sec:discussion} discusses physical implications and open problems. The standalone Lean~4.36.0 formalization is publicly available on GitHub (\url{https://github.com/takkyu2/xxz-transport-lean}) and archived on Zenodo (\url{https://doi.org/10.5281/zenodo.25613557}); Appendix~\ref{app:verification} summarizes the full concordance between manuscript results and formal declarations together with the local verification record.

To keep the scope transparent, we note explicitly what is \emph{not} claimed here: \(W \ge g\ee^{4096}\) and the constants \(C_B, z, c_B\) are conservative existence witnesses rather than estimates of any phase boundary or sharp Mott exponent; we do not assert absolute continuity of \(N\) or \(M\), existence of a pointwise conductivity density \(\sigma(\omega)\), or absence of singular continuous components; and all bounds hold on bounded intervals \(\beta \in [0, B]\), without claiming zero-temperature (\(\beta \to \infty\)) uniformity, infinite-time persistent local memory, or complete infinite-volume local integrals of motion.

\section{Finite-Volume Identities and Variational Bounds}\label{sec:model}

This section fixes the microscopic conventions of the open spin-\(1/2\) XXZ chain and proves Theorem~\ref{thm:finite}, supplying both the discrete redistribution identity used for the low-frequency upper bound and the exact spectral identity for time-integrated current fluctuations.

\subsection{Local currents and continuity identities}\label{subsec:continuity}

On the finite chain \(\{0, 1, \dots, L-1\}\), each basis configuration \(s \in \Omega_L = \{0,1\}^L\) assigns \(z_x(s) = +1/2\) if \(s_x = 1\) and \(-1/2\) if \(s_x = 0\) (and \(z_x(s) = 0\) for \(x \ge L\)). The site operator \(S_x^z \in \Op(L)\) is diagonal with entries \(z_x(s)\). For distinct \(a, b \in \{0, \dots, L-1\}\), let \(\mathrm{swap}_{a,b} \in \Op(L)\) be the symmetric permutation matrix exchanging spins at \(a\) and \(b\). Because \(\mathrm{swap}_{a,b} = 2(S_a^x S_b^x + S_a^y S_b^y + S_a^z S_b^z) + \tfrac{1}{2}\Id\), the nearest-neighbor bond~\eqref{eq:intro-bond} across cut \(k\) (between sites \(k-1\) and \(k\)) is real symmetric, vanishes for \(k = 0\) and \(k \ge L\), and satisfies the operator-norm bound \(\norm{h_{k-1,k}} \le \abs{J}/2 + \abs{\Delta}/4 = g\).

Total magnetization \(M_L^z = \sum_{x=0}^{L-1} S_x^z\) is diagonal with eigenvalue \(\sum_{x=0}^{L-1} z_x(s)\). Since swapping any two coordinates preserves this sum, \(\mathrm{swap}_{k-1,k}\) commutes with \(M_L^z\), and hence every bond \(h_{k-1,k}\) and the full Hamiltonian \(H_L = \sum_{x=0}^{L-1} (h_x S_x^z + h_{x-1,x})\) commute with \(M_L^z\).

For any real coefficients \((u,v) \in \R^2\), the site density \(Q_x = Q_x(u,v)\) in~\eqref{eq:intro-density} is real symmetric and satisfies
\begin{equation}\label{eq:sum-density}
  \sum_{x=0}^{L-1} Q_x
  = u \sum_{x=0}^{L-1} S_x^z + v \sum_{x=0}^{L-1} h_x S_x^z
    + \frac{v}{2} \sum_{x=0}^{L-1} \bigl(h_{x-1,x} + h_{x,x+1}\bigr)
  = u M_L^z + v H_L,
\end{equation}
because \(h_{-1,0} = h_{L-1,L} = 0\) telescopes \(\sum_{x=0}^{L-1} h_{x,x+1} = \sum_{x=0}^{L-1} h_{x-1,x}\). Consequently, the cut currents \(A_k = [H_L, \sum_{x=0}^{k-1} Q_x]\) satisfy the boundary conditions \(A_0 = 0\) and
\begin{equation}\label{eq:current-end}
  A_L = [H_L, u M_L^z + v H_L] = 0,
\end{equation}
as well as the discrete continuity equation \(A_{x+1} - A_x = [H_L, Q_x]\) for all \(0 \le x < L\). Notice also that because \(H_L\) and \(Q_x\) are real symmetric, each cut current \(A_k\) and the total current \(A = \sum_{x=0}^{L-1} A_{x+1}\) are real skew-symmetric: \(A_k^\top = -A_k\) and \(A^\top = -A\).

\begin{lemma}[Discrete redistribution and polarization identities]\label{lem:redistribute}
Suppose \(H_L, Q_x \in \Op(L)\) satisfy \(A_L = 0\). For every real sequence \(f : \Nat \to \R\) (with no boundary restriction) and every family of operators \(B_k \in \Op(L)\), setting \(d_x = f_x + 1 - f_{x+1}\),
\begin{equation}\label{eq:redistribute}
  P = \sum_{x=0}^{L-1} \bigl(d_x B_{x+1} - f_x Q_x\bigr),
  \qquad
  Z = \sum_{x=0}^{L-1} d_x \bigl(A_{x+1} - [H_L, B_{x+1}]\bigr),
\end{equation}
one has the exact identity \(A = [H_L, P] + Z\). In particular, taking \(f_x = x\) and \(B_k = 0\) gives \(d_x = 0\) and the polarization identity \(A = -\bigl[H_L, \sum_{x=0}^{L-1} x Q_x\bigr]\).
\end{lemma}

\begin{proof}
Since \(A_0 = A_L = 0\), telescoping yields \(\sum_{x=0}^{L-1} \bigl(f_{x+1} A_{x+1} - f_x A_x\bigr) = 0\). Adding this zero sum to \([H_L, P] + Z\) and applying \([H_L, Q_x] = A_{x+1} - A_x\) termwise gives
\[
  [H_L, P] + Z
  = \sum_{x=0}^{L-1} \Bigl(d_x A_{x+1} - f_x(A_{x+1} - A_x) + f_{x+1} A_{x+1} - f_x A_x\Bigr)
  = \sum_{x=0}^{L-1} A_{x+1} = A,
\]
because \(d_x - f_x + f_{x+1} = 1\). Setting \(f_x = x\) and \(B_k = 0\) yields \(d_x = 0\), \(Z = 0\), and \(P = -\sum_{x=0}^{L-1} x Q_x\).
\end{proof}

We also record an elementary commutator identity used in Section~\ref{sec:upper} to isolate a local cut inside a diagonalized block. If \(H_L = H_0 + H_{\partial} + H_{\mathrm{out}}\), \(Q_{\mathrm{left}} + Q_{\mathrm{right}} = D_{\mathrm{left}} + D_{\mathrm{right}}\), \([H_0, D_{\mathrm{left}}] = 0\), and \([H_{\mathrm{out}}, Q_{\mathrm{left}} - D_{\mathrm{left}}] = 0\), then \(Q_{\mathrm{left}} - D_{\mathrm{left}} = -(Q_{\mathrm{right}} - D_{\mathrm{right}})\) and
\begin{equation}\label{eq:corrected-cut}
  [H_0, Q_{\mathrm{left}}] - \bigl[H_L, Q_{\mathrm{left}} - D_{\mathrm{left}}\bigr]
  = -\bigl[H_{\partial}, Q_{\mathrm{left}} - D_{\mathrm{left}}\bigr].
\end{equation}

\subsection{Variational Lorentz bound and time integration}\label{subsec:variational}

In the real orthogonal eigenbasis \(U_L\) of \(H_L\), every commutator satisfies \(\widetilde{[H_L, P]}_{ij} = (E_i - E_j)\widetilde{P}_{ij}\). In particular, its diagonal entries vanish, so \(\langle [H_L, P] \rangle_\beta = 0\) for every \(P \in \Op(L)\) and hence \(\langle A \rangle_\beta = 0\) and \(\langle A - [H_L, P] \rangle_\beta = 0\).

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
Claims~(1) and~(2) are~\eqref{eq:current-end} and Lemma~\ref{lem:redistribute}. When \(L = 0\), both sides of Claims~(3) and~(4) vanish identically by the empty-chain convention, so assume \(L \ge 1\). For Claim~(3), let \(y > 0\) and \(P \in \Op(L)\). For any real \(e, z, \xi\), expanding \(((e^2+y^2)\xi - e z)^2 \ge 0\) yields the scalar inequality
\begin{equation}\label{eq:scalar-price}
  \frac{y^2}{e^2 + y^2}\,z^2 \le (z - e\xi)^2 + y^2 \xi^2.
\end{equation}
Integrating \(\lorz(y, e) = y^2/(e^2 + y^2)\) against the discrete measure \(N_L\) in~\eqref{eq:intro-measures} gives
\[
  L\, F_{N_L}(y)
  = \sum_{i,j \in \Omega_L} \frac{p_i + p_j}{2}\,\widetilde{A}_{ij}^2\,\frac{y^2}{(E_i - E_j)^2 + y^2}.
\]
For \(i \ne j\), apply~\eqref{eq:scalar-price} with \(e = E_i - E_j\), \(z = \widetilde{A}_{ij}\), and \(\xi = \widetilde{P}_{ij}\), using \(z - e\xi = \widetilde{(A - [H_L, P])}_{ij}\). For \(i = j\), \(E_i - E_j = 0\) and \(\lorz(y, 0) = 1\), while \(\widetilde{A}_{ii} = \widetilde{(A - [H_L, P])}_{ii}\) (actually both vanish), so \(\widetilde{A}_{ii}^2 \le \widetilde{(A - [H_L, P])}_{ii}^2 + y^2(\widetilde{P}_{ii} - \langle P \rangle_\beta)^2\). Summing with the nonnegative symmetrized Gibbs weights \((p_i + p_j)/2\), using \(\langle A - [H_L, P] \rangle_\beta = 0\), and dividing by \(L\) yields~\eqref{eq:finite-var}. Note that \(P\) need not be symmetric.

For Claim~(4), fix any \(T \in \R\). Direct complex integration gives, for every \(e \in \R\) (including \(e = 0\) and \(T = 0\)),
\[
  \int_0^T \ee^{\ii e t}\,\dd t = \ee^{\ii T e/2}\, T \sinc(T e / 2),
\]
so \(\abs{\int_0^T \ee^{\ii e t} (\ii \widetilde{A}_{ij})\,\dd t}^2 = \widetilde{A}_{ij}^2\,(T \sinc(T e/2))^2\). Because \(A^\top = -A\) implies \(\widetilde{A}_{ji} = -\widetilde{A}_{ij}\) (hence \(\widetilde{A}_{ji}^2 = \widetilde{A}_{ij}^2\)) and \((T\sinc(Te/2))^2\) is even in \(e\), swapping summation indices \((i, j)\) gives
\[
  \sum_{i,j} p_i \widetilde{A}_{ij}^2 \bigl(T \sinc(T(E_i - E_j)/2)\bigr)^2
  = \sum_{i,j} \frac{p_i + p_j}{2}\,\widetilde{A}_{ij}^2 \bigl(T \sinc(T(E_i - E_j)/2)\bigr)^2,
\]
without any nondegeneracy assumption on \(E_i\). Dividing by \(L\) yields \(\mathcal{A}_L(T) = V_{N_L}(T)\).
\end{proof}

Substituting the redistribution identity of Lemma~\ref{lem:redistribute} into~\eqref{eq:finite-var} gives the basic trial inequality used throughout Section~\ref{sec:upper}:
\begin{equation}\label{eq:trial-bound}
  F_{N_L}(y) \le \frac{\Var_\beta(Z) + y^2 \Var_\beta(P)}{L}.
\end{equation}

\section{Thermal Clustering and Thermodynamic Limit}\label{sec:thermal}

To control the trial variances in~\eqref{eq:trial-bound} and construct a single deterministic thermodynamic limit simultaneously for all \((\beta, u, v)\), we establish finite-temperature Gibbs clustering directly in the ambient matrix algebra \(\Op(L)\), without invoking partial traces or external clustering theorems (for general one-dimensional imaginary-time locality and clustering results without translation invariance, see~\cite{Araki1969,PerezGarcia2023,Kimura2025}).

For any subset \(E \subseteq \Nat\), we say that \(X \in \Op(L)\) is \emph{supported on \(E\)} if \(X_{st} = 0\) whenever \(s\) and \(t\) differ at some site outside \(E\), and flipping any subset of spins outside \(E\) simultaneously in both \(s\) and \(t\) leaves \(X_{st}\) unchanged. Equivalently, \(X\) acts as the identity tensor factor outside \(E \cap \{0, \dots, L-1\}\), so operators supported on disjoint sets commute and their normalized traces factorize. For integers \(0 \le a < b \le L\), let \(H_{a,b} = \sum_{x=a}^{b-1} h_x S_x^z + \sum_{x=a+1}^{b-1} h_{x-1,x}\) denote the segment Hamiltonian supported on \([a, b) = \{a, \dots, b-1\}\), and let \(S_{a,b} = \ee^{-(\beta/2) H_{a,b}}\) be the symmetric half-Gibbs matrix. Thus \(S_{0,L}^2 = \ee^{-\beta H_L}\), and for any \(X \in \Op(L)\) we write \(\E_{S}[X] = \Tr(X S S^\top)/\Tr(S S^\top)\), so \(\E_{S_{0,L}}[X] = \langle X \rangle_\beta\).

\subsection{Layered Duhamel restoration of a severed bond}\label{subsec:duhamel}

Let \(B \ge 0\) and \(\sup_x \abs{h_x} \le W\), and write \(\sigma = W/2 + g\) for the per-site norm bound. Fix \(0 \le a < k < b \le L\) and sever the single bond \(h_{k-1,k}\) across cut \(k\). For each shell radius \(n \in \Nat\), set \(\ell_n = \max(a, k - (n+1))\), \(r_n = \min(b, k + (n+1))\), \(Y_n = H_{\ell_n, r_n}\), and \(X_n = Y_n - h_{k-1,k} = H_{\ell_n, k} + H_{k, r_n}\). For \(t = \beta/2 \in [0, B/2]\), define the local relative Gibbs factor
\begin{equation}\label{eq:rel-factor}
  R_n(t) = \ee^{t X_n} \ee^{-t Y_n},
  \qquad
  \supp R_n(t) \subseteq [k - (n+1), k + (n+1)).
\end{equation}
Once \(n \ge L\), we have \(Y_n = H_{a,b}\) and \(X_n = H_{a,k} + H_{k,b}\), so the full half-Gibbs matrix factorizes as \(S_{a,b} = S_{a,k} S_{k,b} R(t)\) with \(R(t) = R_{\max(L,n)}(t)\).

\begin{lemma}[Layered Duhamel approximation]\label{lem:layered}
Let \((X_n, Y_n)_{n \ge 0}\) be sequences in \(\Op(L)\) obeying \(\norm{X_n} + \norm{Y_n} \le c_0 (n+1)\) and \(X_n = X_{n+1} + V_n\), \(Y_n = Y_{n+1} + V_n\) with \(2\norm{V_n} \le c_1\) such that \(V_{j+1}\) commutes with \(X_j\) and \(Y_j\) for all \(j \in \Nat\). For any \(T \ge 0\), setting \(M_{\mathrm{st}}(c_0, c_1, T) = \ee^{c_0 T} \exp(2 \ee^{c_0 T} c_1 T) \ge 1\), the increments \(d_0(t) = R_0(t)\) and \(d_{n+1}(t) = R_{n+1}(t) - R_n(t)\) satisfy, for all \(0 \le t \le T\) and all \(m \ge n \ge 0\),
\begin{equation}\label{eq:layered-bound}
\begin{aligned}
  \norm{d_n(t)} &\le \ee^{c_0(n+1)t}\,\frac{(c_1 t)^n}{n!},
  \qquad
  \norm{R_m(t)} \le M_{\mathrm{st}}(c_0, c_1, T), \\
  \norm{R_m(t) - R_n(t)} &\le M_{\mathrm{st}}(c_0, c_1, T)\,2^{-n}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
For \(n = 0\), \(\norm{R_0(t)} \le \ee^{t(\norm{X_0} + \norm{Y_0})} \le \ee^{c_0 t}\). Differentiating \(R_{n+1}(s) - R_n(s)\) in \(s \in [0, t]\) and integrating via Duhamel's formula shows that the perturbation \(V_n\) enters only through the commutator \([V_n, R_n(s)]\). For \(n = j + 1 \ge 1\), \(V_n\) commutes with both \(X_j\) and \(Y_j\), hence with \(R_j(s)\), so \([V_n, R_n(s)] = [V_n, d_n(s)]\). Inductively,
\[
  \norm{d_{n+1}(t)}
  \le \int_0^t \ee^{c_0(n+2)(t-s)}\, 2\norm{V_n}\,\norm{d_n(s)}\,\dd s
  \le \ee^{c_0(n+2)t}\, c_1 \int_0^t \frac{(c_1 s)^n}{n!}\,\dd s
  = \ee^{c_0(n+2)t}\,\frac{(c_1 t)^{n+1}}{(n+1)!}.
\]
Multiplying by \(2^n\) and summing over \(i \in [n+1, m]\) gives
\[
  2^n \norm{R_m(t) - R_n(t)}
  \le \sum_{i=n+1}^m 2^i \norm{d_i(t)}
  \le \ee^{c_0 t} \sum_{i=0}^\infty \frac{(2 \ee^{c_0 t} c_1 t)^i}{i!}
  = M_{\mathrm{st}}(c_0, c_1, t) \le M_{\mathrm{st}}(c_0, c_1, T),
\]
and the same sum from \(i = 0\) gives \(\norm{R_m(t)} \le M_{\mathrm{st}}(c_0, c_1, T)\).
\end{proof}

Applying Lemma~\ref{lem:layered} to \((X_n, Y_n)\) with \(c_0 = c_1 = 4\sigma\) and \(T = B/2\) (and symmetrically to \((Y_n, X_n)\) for the inverse \(R_n^{-1}\)) produces a single volume-independent constant \(M_{\mathrm{st}} = M_{\mathrm{st}}(B) := M_{\mathrm{st}}(4\sigma, 4\sigma, B/2) \ge 1\) such that for every cut \(k \in (a, b)\), every \(\beta \in [0, B]\), and every \(n \in \Nat\), both \(R = R_{\max(L,n)}(\beta/2)\) and \(R_n = R_n(\beta/2)\) are \(M_{\mathrm{st}}\)-stable (\(\norm{A}, \norm{A^{-1}} \le M_{\mathrm{st}}\)) and obey \(\norm{R - R_n} \le M_{\mathrm{st}} 2^{-n}\).

\subsection{Alternating bilinear contraction and block variance}\label{subsec:clustering}

To obtain clustering for general (not necessarily symmetric) real observables such as skew-symmetric currents, we pair left insertions \(C, D \in \Op(L)\) against a right observable \(Y\) (\(\norm{Y} \le 1\)) using the trace quadratic weight \(Z_S(C, D) = \Tr(C^\top D S S^\top)\) and its symmetric average \(z_S(C, D) = \tfrac{1}{2}\bigl(Z_S(C, C) + Z_S(D, D)\bigr)\). Alternating between the two placements \(\mathcal{P}_{\mathrm{left}}(S, Y) = Y S S^\top\) and \(\mathcal{P}_{\mathrm{sym}}(S, Y) = S Y S^\top\), set
\begin{equation}\label{eq:two-pairings}
  F_{\mathrm{left}}(S; C, D, Y) = \Tr\bigl(C^\top D Y S S^\top\bigr),
  \qquad
  F_{\mathrm{sym}}(S; C, D, Y) = \Tr\bigl(C^\top D S Y S^\top\bigr),
\end{equation}
and for \(\varsigma \in \{\mathrm{left}, \mathrm{sym}\}\), let \(\mathcal{B}_i(S, Y; \varsigma, \tau, \varepsilon)\) assert the bilinear clustering bound \(\abs{F_\varsigma(S; C, D, Y) - \tau Z_S(C, D)} \le \varepsilon\, z_S(C, D)\) for all \(C, D\) supported on \([0, i)\). Evaluating at \(C = D = \Id\) shows that if \(S = S^\top \ne 0\), then \(\abs{\E_S[Y] - \tau} \le \varepsilon\).

\begin{proposition}[Alternating contraction and stretched-exponential clustering]\label{prop:cluster}
Let \(M_{\mathrm{st}} \ge 1\) be the stability constant from Section~\ref{subsec:duhamel}, and set \(\delta = M_{\mathrm{st}}^{-2}\), \(\alpha = \delta^2 = M_{\mathrm{st}}^{-4}\), \(q = 1 - \alpha/2 \in [1/2, 1)\), and \(K_M = 1 + 12 M_{\mathrm{st}}^4 / \alpha\).
\begin{enumerate}
  \item \emph{Single step.} Suppose \(S = P Q R\) with \(P\) supported on \([0, k)\), \(Q = Q^\top \ne 0\) supported on \([k, \infty)\), \(Y\) supported on \([l, \infty)\) (\(\norm{Y} \le 1\)), \(i \le k \le j \le l\), \(R\) and \(V\) both \(M_{\mathrm{st}}\)-stable with \(V\) supported on \([0, j)\) and \(\norm{R - V} \le \eta\). If \(\mathcal{B}_j(Q, Y; \bar{\varsigma}, \tau, \varepsilon)\) holds for the opposite pairing \(\bar{\varsigma}\) with \(\abs{\tau} \le 1\) and \(\varepsilon \in [0, 1]\), then \(\mathcal{B}_i(S, Y; \varsigma, \tau', \varepsilon')\) holds with \(\tau' = (1-\alpha)\tau + \alpha \E_Q[Y]\) and \(\varepsilon' = (1-\alpha)\varepsilon + 6 M_{\mathrm{st}}^3 \eta\).
  \item \emph{Iterated clustering.} With reach \(r(n) = n(n+1)\), whenever \(0 \le a < b \le L\), \(a \le i\), \(i + r(n) \le j \le b\), and \(X, Y \in \Op(L)\) are supported on \([0, i)\) and \([j, \infty)\) respectively, the connected pairings \(c_\varsigma(S_{a,b}; X, Y) = \Tr(X\,\mathcal{P}_\varsigma(S_{a,b}, Y))/\Tr(S_{a,b}^2) - \E_{S_{a,b}}[X]\E_{S_{a,b}}[Y]\) obey
  \begin{equation}\label{eq:cluster-decay}
    \abs{c_\varsigma(S_{a,b}; X, Y)} \le 2 K_M q^n \norm{X}\norm{Y}.
  \end{equation}
  Moreover, setting \(\tilde{r}(n) = r(n) + n + 1\) and \(C_{\mathrm{cut}}(M_{\mathrm{st}}) = (4 + 2 K_M) M_{\mathrm{st}}^4\), any \(Y\) supported on \([a + \tilde{r}(n), b - \tilde{r}(n))\) with \(a < b \le L\) satisfies the local window replacement bound
  \begin{equation}\label{eq:window-replace}
    \abs{\langle Y \rangle_\beta - \E_{S_{a,b}}[Y]} \le 2\,C_{\mathrm{cut}}(M_{\mathrm{st}})\, q^n \norm{Y}.
  \end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), replace \(R\) by the local approximation \(V\) supported on \([0, j)\) with Gram matrix \(G = V V^\top\). By \(M_{\mathrm{st}}\)-stability, \(\delta \Id \le G \le M_{\mathrm{st}}^2 \Id\) and \(S_0 S_0^\top \le M_{\mathrm{st}}^2 S S^\top\) where \(S_0 = P Q\). Writing \(G = \delta \Id + T^\top T\) with \(T\) supported on \([0, j)\) splits the approximated pairing into a factorized piece and a shifted opposite-type pairing on \(Q\): cycling the trace turns \(\varsigma\) on \(P Q\) into \(\bar{\varsigma}\) on \(Q\) because \(V\) commutes with \(Y\), yielding
\[
  F_\varsigma^{\mathrm{loc}}(S_0, G; C, D, Y)
  = \delta \E_Q[Y]\, Z_{S_0}(C, D) + F_{\bar{\varsigma}}\bigl(Q;\, T(D P)^\top,\, T(C P)^\top,\, Y\bigr).
\]
Both new left insertions \(T(DP)^\top\) and \(T(CP)^\top\) are supported on \([0, j)\), so the inductive hypothesis applies with error \(\varepsilon\bigl(z_{S_0 G^{1/2}}(C, D) - \delta z_{S_0}(C, D)\bigr)\). Since \(\alpha S_0 G S_0^\top \le \delta S_0 S_0^\top\) (as \(\alpha M_{\mathrm{st}}^2 = \delta\)) and \(\abs{\E_Q[Y] - \tau} \le \varepsilon\), recentering at \(\tau' = (1-\alpha)\tau + \alpha \E_Q[Y]\) contracts the approximation error to \((1-\alpha)\varepsilon\, z_{S_0 G^{1/2}}(C, D)\). Passing back from \(V\) to \(R\) incurs three terms of size \(2 M_{\mathrm{st}} \eta\, z_{S_0}(C, D) \le 2 M_{\mathrm{st}}^3 \eta\, z_S(C, D)\), giving total error \((1-\alpha)\varepsilon + 6 M_{\mathrm{st}}^3 \eta\).

For~(2), induct on \(n\) with cut \(k = i + 1\) and shift \(i' = k + (n+1) = i + n + 2\), using \(r(n+1) = r(n) + 2(n+1)\) and \(\eta = M_{\mathrm{st}} 2^{-n}\). Since \(q = 1 - \alpha/2 \ge 1/2\), the recurrence \((1-\alpha)(K_M q^n) + 6 M_{\mathrm{st}}^4 2^{-n} \le K_M q^{n+1}\) closes with \(\varepsilon_n = \min(1, K_M q^n)\). If \(X = 0\) or \(Y = 0\), \eqref{eq:cluster-decay} is trivial; otherwise normalizing by \(\norm{X}\) and \(\norm{Y}\), evaluating \(\mathcal{B}_i\) at \((C, D) = (\Id, X/\norm{X})\), and adding \((\tau - \E[Y])\E[X]\) gives~\eqref{eq:cluster-decay}. For~\eqref{eq:window-replace}, sever one boundary bond at a time via the exact identity \(\E_{S R}[Y] - \E_S[Y] = (\Tr(S S^\top)/\Tr((SR)(SR)^\top))\, c_{\mathrm{sym}}(S; R R^\top, Y)\); replacing the nonlocal Gram matrix \(R R^\top\) by its local approximation \(V V^\top\) incurs error \(\norm{R R^\top - V V^\top} \le 2 M_{\mathrm{st}}^2 2^{-n}\), after which applying~\eqref{eq:cluster-decay} to \(V V^\top\) on the severed chain bounds each cut by \(C_{\mathrm{cut}}(M_{\mathrm{st}}) q^n \norm{Y}\). Combining the left and right cuts yields~\eqref{eq:window-replace}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:thermal-var}]
Define the symmetrized Gibbs covariance of any \(X, Y \in \Op(L)\) by
\[
  \Cov_\beta(X, Y)
  = \tfrac{1}{2}\langle X Y^\top + X^\top Y \rangle_\beta - \langle X \rangle_\beta \langle Y \rangle_\beta
  = \tfrac{1}{2}\bigl(c_{\mathrm{left}}(S_{0,L}; X, Y^\top) + c_{\mathrm{left}}(S_{0,L}; X^\top, Y)\bigr),
\]
so that \(\Var_\beta(X) = \Cov_\beta(X, X)\). Set \(\phi_{M_{\mathrm{st}}}(d) = (2 K_M / q^3)\, q^{\lfloor \sqrt{d} \rfloor}\). Because \(\sum_{d=0}^{N^2-1} q^{\lfloor\sqrt{d}\rfloor} = \sum_{j=0}^{N-1} (2j+1) q^j\), the sequence \(\phi_{M_{\mathrm{st}}}\) is summable over \(d \in \Nat\) with finite sum \(Z_M = \sum_{d=0}^\infty \phi_{M_{\mathrm{st}}}(d)\). For any two block operators \(A_i, A_j\) supported on the enlarged blocks \(S_i, S_j\) with \(i \le j\) and \(\lfloor\sqrt{j - i}\rfloor > 3\), setting \(n = \lfloor\sqrt{j - i}\rfloor - 3\) gives \(i m + m + 1 + r(n) \le j m - 1\) (since \(m \ge 1\) and \(r(n) + 3 \le (n+3)^2 \le j - i\)). If \(j m - 1 < L\), Proposition~\ref{prop:cluster}(2) yields \(\abs{\Cov_\beta(A_i, A_j)} \le \phi_{M_{\mathrm{st}}}(\abs{i - j}) \norm{A_i}\norm{A_j}\); if \(j m - 1 \ge L\), then \(A_j\) acts trivially on every site of \(\{0, \dots, L-1\}\) and is therefore a scalar multiple of \(\Id\), so \(\Cov_\beta(A_i, A_j) = 0\). For \(\lfloor\sqrt{\abs{i-j}}\rfloor \le 3\), the trivial bound \(2 \norm{A_i}\norm{A_j} \le \phi_{M_{\mathrm{st}}}(\abs{i-j}) \norm{A_i}\norm{A_j}\) holds directly. Expanding \(\Var_\beta(\sum_{i=0}^{n-1} A_i) = \sum_{i,j} \Cov_\beta(A_i, A_j)\) and applying Schur's test gives~\eqref{eq:thermal-var} with \(D = 2(Z_M + 1)\).
\end{proof}

\subsection{Deterministic thermodynamic limit}\label{subsec:thermo}

Fix \(J, \Delta \in \R\) and \(W > 0\). To prove Theorem~\ref{thm:thermo} without ever choosing a disorder-continuous eigenbasis or intersecting uncountably many events across \((\beta, u, v)\), we represent the bilateral exponential moments of \(N_L\) via imaginary-time matrix exponentials. Define \(\mathcal{E}_H(O, t) = \ee^{t H} O \ee^{-t H}\). In the eigenbasis of \(H_L\), \(\widetilde{\mathcal{E}_{H_L}(A, t)}_{ij} = \ee^{t(E_i - E_j)} \widetilde{A}_{ij}\). Since \(\langle A \rangle_\beta = 0\) and \(A = \sum_{k=1}^{L-1} A_k\), where each internal cut current \(A_k = u [h_{k-1,k}, S_{k-1}^z] + \tfrac{v}{2}\bigl([h_{k-1,k}, h_{k-1} S_{k-1}^z + h_{k-2,k-1}] + [h_k S_k^z + h_{k,k+1}, h_{k-1,k}]\bigr)\) is supported on the \(4\)-site strip \(\{k-2, k-1, k, k+1\}\), the bilateral Laplace transform of \(N_L\) at any real \(t \in \R\) expands as
\begin{equation}\label{eq:mgf-pairs}
  \int_\R \ee^{t e}\,\dd N_L(e)
  = \frac{1}{L}\sum_{k=1}^{L} \sum_{\ell=1}^{L} K_L(k, \ell; \beta, u, v, t),
  \qquad
  K_L(k, \ell) = \Cov_\beta\bigl(\mathcal{E}_{H_L}(A_k, t),\, A_\ell\bigr).
\end{equation}

For \(0 < k < L\) and \(n \in \Nat\), let \(Y_{k,n} = H_{\max(0, k-(n+3)),\,\min(L, k+(n+3))}\) and \(X_{k,n} = Y_{k,n} - Y_{k,0}\). Because \(X_{k,n}\) acts outside the strip \(\{k-2, k-1, k, k+1\}\), it commutes with \(A_k\), giving the factorization
\[
  \mathcal{E}_{Y_{k,n}}(A_k, t)
  = \bigl(\ee^{t Y_{k,n}} \ee^{-t X_{k,n}}\bigr)\, A_k\, \bigl(\ee^{t X_{k,n}} \ee^{-t Y_{k,n}}\bigr).
\]
Applying Lemma~\ref{lem:layered} to \((t X_{k,n}, t Y_{k,n})\) yields a volume-independent constant \(\Theta(t) \ge 0\) such that
\begin{equation}\label{eq:evolve-approx}
  \norm{\mathcal{E}_{H_L}(A_k, t)} \le \Theta(t)\norm{A_k},
  \qquad
  \norm{\mathcal{E}_{H_L}(A_k, t) - \mathcal{E}_{Y_{k,n}}(A_k, t)} \le 2\Theta(t)\norm{A_k}\,2^{-n}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:thermo}]
Fix any bounded parameter box \((\beta, u, v, t) \in [0, B] \times [-N_0, N_0]^3\). Combining~\eqref{eq:evolve-approx} at radius \(n = \max(0, \lfloor\sqrt{\abs{k-\ell}}\rfloor - 3)\) with Proposition~\ref{prop:cluster}(2) gives a summable distance-decay bound:
\begin{equation}\label{eq:kernel-decay}
  \abs{K_L(k, \ell)} \le 3 P_0\,\phi_{M_{\mathrm{st}}}(\abs{k - \ell}),
\end{equation}
with \(\mu(u, v) := \abs{u}/2 + \abs{v}\sigma\) and \(P_0 = \Theta(t)\,(2 g\,\mu(u,v))^2\) bounding \(\norm{\mathcal{E}_{Y_{k,n}}(A_k, t)}\norm{A_\ell}\). Because \(\langle A_\ell \rangle_\beta = 0\), \(K_L(k, \ell)\) equals the Gibbs mean of the symmetrized product \(\tfrac{1}{2}\bigl(\mathcal{E}_{H_L}(A_k, t) A_\ell^\top + \mathcal{E}_{H_L}(A_k, t)^\top A_\ell\bigr)\). Replacing \(\mathcal{E}_{H_L}\) by \(\mathcal{E}_{Y_{k,n}}\) and applying the window bound~\eqref{eq:window-replace} on an interval \([a, b)\) containing both supports plus buffer widths \(\tilde{r}(n)\) shows that \(K_L(k, \ell)\) matches a purely local finite-box Gibbs expectation \(r_{m,k',\ell',n}(\beta, u, v, t; h_{[a, a+m)})\) up to an error \(4 P_0 2^{-n} + 2\,C_{\mathrm{cut}}(M_{\mathrm{st}}) q^n P_0 \to 0\) as \(n \to \infty\), uniformly in \(L\) and the starting position \(a\).

Crucially, \(r_{m,k',\ell',n}\) is built solely from finite-dimensional matrix exponentials and strictly positive traces, so it is jointly continuous in \((h_{[a, a+m)}, \beta, u, v, t)\). On each compact cube \(K_{N_0} = [-N_0, N_0]^4\), applying the strong law of large numbers in the separable Banach space \(C(K_{N_0}, \R)\) along each residue class \(x \equiv j \pmod m\) of disjoint \(m\)-windows, decomposing \(r = r_+ - r_-\) to average across all \(m\) residue classes, and intersecting over the \emph{countable} set of integers \((m, k', \ell', n, N_0)\) yields a single \(\Prob_W\)-probability-one event \(\mathcal{R}\) on which \(\sup_x \abs{h_x} \le W\) and every local window average converges to its disorder expectation simultaneously for all \((\beta, u, v, t) \in \R^4\).

Summing~\eqref{eq:mgf-pairs} by fixed offset \(d = \ell - k\), the summable tail~\eqref{eq:kernel-decay} and local approximation imply that for every \(h \in \mathcal{R}\), every \(\beta \ge 0\), and every \((u, v, t) \in \R^3\), the bilateral Laplace transform \(\Lambda_L(t) = \int_\R \ee^{t e}\,\dd N_L(e)\) converges to a deterministic limit \(f_{\beta,u,v}(t)\) independent of \(h \in \mathcal{R}\). By Markov's inequality on \(\ee^e + \ee^{-e}\),
\[
  N_L\bigl([-n, n]^c\bigr) \le \ee^{-n}\bigl(\Lambda_L(1) + \Lambda_L(-1)\bigr),
\]
so \((N_L)_{L \ge 1}\) is uniformly bounded in total mass (from \(t = 0\)) and uniformly tight (from \(t = \pm 1\)), hence precompact in the weak topology on finite Borel measures. For any cluster point \(\nu\) and capped continuous function \(g_{t,k}(e) = \min(\ee^{te}, k)\), the elementary bound \(k(\ee^{te} - g_{t,k}(e)) \le \ee^{2te}\) yields
\[
  \int g_{t,k}\,\dd\nu \le f_{\beta,u,v}(t) \le \int g_{t,k}\,\dd\nu + \frac{f_{\beta,u,v}(2t)}{k}.
\]
Sending \(k \to \infty\) by monotone convergence shows that \(\ee^{te}\) is \(\nu\)-integrable and \(\int \ee^{te}\,\dd\nu = f_{\beta,u,v}(t)\) for all \(t \in \R\). By uniqueness of bilateral Laplace transforms (via analytic continuation to the complex strip), the cluster point \(\nu = N(\beta, u, v)\) is unique and deterministic, so \(N_L \Rightarrow N(\beta, u, v)\). Finally, since \(0 < \km(\beta, e) \le 1\) is bounded and continuous, multiplying by \(\km(\beta, \cdot)\) immediately transfers weak convergence to \(M_L \Rightarrow M(\beta, u, v)\).
\end{proof}

\section{Frequency-Ordered Local Diagonalization}\label{sec:diag}

This section outlines the unconditional local diagonalization of an isolated \(m\)-site block under the strong-disorder hypothesis \(J\Delta \ne 0\) and \(W \ge g\ee^{4096}\) (cf.~\cite[Theorem~1]{DeRoeck2025} for a related finite-chain locality estimate). The construction yields an exact magnetization-preserving orthogonal rotation with two-sided exponential quasi-locality at rate \(b = 7\lambda/16\) on a measurable event of probability at least \(\ee^{-a m}\), without invoking any level-spacing or limited level-attraction hypothesis.

\subsection{Multiscale avoidance and pivot slicing}\label{subsec:avoidance}

Rescale all fields on a block of length \(m > 0\) by \(x_i = h_i / W \in [-1, 1]\) and the couplings by \((J', \Delta') = (J/W, \Delta/W)\). Setting \(\lambda = \log(W/g) \ge 4096\) and \(\lambda_0 = \lambda/64 \ge 64\), the rescaled coupling satisfies \(g' = \abs{J'}/2 + \abs{\Delta'}/4 = g/W = \ee^{-64\lambda_0}\). Each coordinate law \(\mu_i\) is the uniform measure on \([-1, 1]\), which satisfies the uniform interval-density bound
\begin{equation}\label{eq:thin}
  \mu_i([l, r]) \le 2(r - l) \qquad (\forall\, l \le r),
\end{equation}
with room to spare (indeed density \(1/2 \le 2\); the same bound~\eqref{eq:thin} also holds for the conditioned positive-field law on \([1/20, 1]\) used in Section~\ref{sec:absorption}, whose density is \(20/19 \le 2\)).

\begin{lemma}[Multiscale subinterval avoidance]\label{lem:avoidance}
Fix \(m \in \Nat\), \(0 \le a \le 1/2\), and product probability measure \(\mu = \bigotimes_{i=0}^{m-1} \mu_i\) on \(\R^m\). Suppose that for every \(0 \le i < j \le m\), the bad event \(R(i, j) \subseteq \R^m\) is measurable, depends only on coordinates in \([i, j)\), and satisfies \(\mu(R(i, j)) \le 2a\,\ee^{-2(j-i)}\). Then the simultaneous avoidance event \(E_m = \bigcap_{0 \le i < j \le m} R(i, j)^c\) is measurable and obeys
\begin{equation}\label{eq:avoidance}
  \mu(E_m) \ge \ee^{-a m}.
\end{equation}
\end{lemma}

\begin{proof}
Let \(p_n = \mu(E_n)\) where \(E_n = \bigcap_{0 \le i < j \le n} R(i, j)^c\) (\(p_0 = 1\)). Any configuration in \(E_n \setminus E_{n+1}\) violates some \(R(n-j, n+1)\) (\(0 \le j \le n\)) while lying in \(E_{n-j}\). Since \(E_{n-j}\) depends on \([0, n-j)\) and \(R(n-j, n+1)\) depends on \([n-j, n+1)\), independence yields
\[
  p_n \le p_{n+1} + \sum_{j=0}^{n} p_{n-j}\,\mu\bigl(R(n-j, n+1)\bigr)
  \le p_{n+1} + \sum_{j=0}^{n} p_{n-j}\, 2a\,\ee^{-2(j+1)}.
\]
By strong induction on \(n\), if \(p_{i+1} \ge \ee^{-a} p_i\) for all \(i < n\), then \(p_{n-j} \le \ee^{aj} p_n\), so using \(\ee^{-2} \le 1/6\) and \(\ee^{a-2} \le 1/2\) (as \(a \le 1/2\)) gives
\[
  \sum_{j=0}^{n} p_{n-j}\, 2a\,\ee^{-2(j+1)}
  \le 2a\, p_n \sum_{j=0}^{n} \frac{1}{6}\, 2^{-j}
  \le \frac{2a}{3}\, p_n.
\]
Since \(\ee^{-a} + 2a/3 \le 1\) for \(0 \le a \le 1/2\), it follows that \(p_{n+1} \ge \ee^{-a} p_n\), and induction gives \(p_m \ge \ee^{-am}\).
\end{proof}

To bound the subinterval bad probabilities without level-spacing hypotheses, we control energy denominators via single-coordinate Fubini slicing. A \emph{resonance constraint} \(z = (S_z, i_z, \omega_z, d_z)\) consists of a coordinate support \(S_z \subseteq \{0,\dots,m-1\}\), a pivot \(i_z \in S_z\), a weight \(\omega_z \ge 1\), and a measurable gap function \(d_z : \R^m \to \R\) depending only on \(S_z\) that is uniformly inverse-Lipschitz in the pivot coordinate:
\begin{equation}\label{eq:steep}
  \abs{u - v} \le 2\,\abs{d_z(x[i_z \mapsto u]) - d_z(x[i_z \mapsto v])}
  \qquad (\forall\, x \in \R^m,\; u, v \in \R).
\end{equation}
On the resonance event \(E_{\lambda_0}(z) = \{x : \abs{d_z(x)} \le 2\ee^{-\lambda_0 \omega_z}\}\), every single-coordinate slice in \(i_z\) has diameter at most \(8\ee^{-\lambda_0 \omega_z}\), hence \(\mu_{i_z}\)-measure at most \(16\ee^{-\lambda_0 \omega_z} \le \ee^{-(\lambda_0 - 3)\omega_z}\) by~\eqref{eq:thin} and \(16 \le \ee^3\). Whenever a list of constraints \((z_1, \dots, z_r)\) is \emph{ordered} so that each pivot \(i_{z_p}\) lies outside \(\bigcup_{q > p} S_{z_q}\), iterated Fubini integration immediately gives
\begin{equation}\label{eq:mark-prob}
  \mu\!\left(\bigcap_{p=1}^{r} E_{\lambda_0}(z_p)\right)
  \le \exp\!\left(-(\lambda_0 - 3)\sum_{p=1}^{r} \omega_{z_p}\right).
\end{equation}

\subsection{Tree-coded resonance avoidance}\label{subsec:hazards}

Off-diagonal terms are eliminated across geometrically increasing frequency stages \(k \in \Nat\) with scale weights \(\omega_k = (5/4)^k\) and enlargement radii \(\rho_k = \lfloor \omega_k / 28 \rfloor\). For each subinterval \([a, b)\) of length \(\ell = b - a\), the bad event is the union of two families of resonance events:
\begin{enumerate}
  \item \emph{Short resonances} (\(\ell - 1 < 15\omega_k\)): at most \(4^\ell\) single-constraint resonance events at stage \(k\). For \(\lambda_0 \ge 64\), a direct union bound gives total probability at most \(\ee^{-\lambda_0/8} \ee^{-2\ell}\).
  \item \emph{Long multi-stage histories} (\(\ell \ge 16\)): encoded as prefix-free subintervals of \([0, 1)\) with total length at most \(1\), parameterized by terminal width sum \(P \ge 0\), expansion cost \(T \ge 0\) above truncated branches, and total selected constraint weight \(Y \ge 1\) satisfying \(\ell - 1 \le P + T/14\) and \(Y > P/3 + T/100\). Because \(\lambda_0 \ge 64\) forces
  \[
    \frac{52}{3} P + \frac{12}{25} T - 2(\ell - 1) + 7 Y + \frac{\lambda_0}{8} + 2\ell
    \le (\lambda_0 - 3) Y,
  \]
  summing~\eqref{eq:mark-prob} over all coded long histories again gives probability at most \(\ee^{-\lambda_0/8} \ee^{-2\ell}\).
\end{enumerate}
Applying Lemma~\ref{lem:avoidance} with \(a = \ee^{-\lambda_0/8} \le 1/2\) yields a single measurable good-field event \(E_{\mathrm{good}}\) with \(\mu(E_{\mathrm{good}}) \ge \exp(-\ee^{-\lambda_0/8} m)\).

To guarantee that every multi-stage operator history preserves the required support-weight margin for a fixed resonance assignment on \(E_{\mathrm{good}}\), each generated operator term carries a weight triple \((y, k, \Phi)\) recording its matrix unit \(y\), stage index \(k\), and combinatorial weight \(\Phi\) defined recursively by \(\Phi_{\mathrm{bond}} = 60\) on initial bonds and \(\Phi_{\mathrm{parent}} = \sum_{c} \Phi_c - (3(t - 1) + \tfrac{2}{5} t)\omega_k\) at a stage-\(k\) expansion vertex of order \(t \ge 1\) combining between \(t\) and \(3t\) child terms; a term is \emph{admissible} if \(28\,\mathrm{width}(y) + 12\omega_k \le \Phi\). At each vertex, the parent's bond-interval allocation \(C\) is distributed left-to-right among its children, controlling boundary excess, while surviving unary resonances are either recorded as active resonances or absorbed into the boundary remainder. Given a separated list of active resonances satisfying the prefix-coding weight compatibility condition, greedily selecting an active resonance of largest stage \(k\) and discarding all others whose support covers its pivot \(i\) removes at most two resonances per stage \(j \le k\), hence weight at most \(2\sum_{j=0}^{k} (5/4)^j \le 10\omega_k\). The resulting ordered subsequence obeys~\eqref{eq:mark-prob} and matches a prefix-coded history, forcing the total active-resonance weight to obey \(W_{\mathrm{res}} \le 10(P/3 + T/100)\) on \(E_{\mathrm{good}}\), which closes the weight-balance inequality and proves inductively that every resonant history remains admissible at every stage.

\subsection{Iterative Schrieffer--Wolff flow}\label{subsec:sw}

Each stage \(k\) maintains a diagonal family \(D_k\) and an off-diagonal residual family \(V_k\) of magnetization-preserving matrix-unit operators, with per-site weighted operator norm bounded uniformly by \(\ee^{-\lambda_0}\). To avoid singular denominators and control how diagonal terms from wider intervals depend on exterior spins, off-diagonal terms are enlarged by radius \(\rho_k\), split into resonant (slow) and nonresonant (fast) parts via the piecewise-linear Lipschitz cutoff \(\chi_d(u) = \max(0, \min(1, \abs{du} - 1))\), and inverted via a globally Lipschitz regularized inverse \(\psi_d(u)\) matching \(1/u\) whenever \(d\abs{u} \ge 1/2\), with \(d = \ee^{\lambda_0 \omega_k} > 0\). Whenever \(d\min\{\abs{x}, \abs{y}, \abs{z}, \abs{v}, \abs{y + z - x}\} \ge 1/2\), mixed inverse differences across four endpoints obey the exact algebraic decomposition
\[
  \frac{1}{v} - \frac{1}{y} - \frac{1}{z} + \frac{1}{x}
  = -\frac{v - y - z + x}{(y + z - x) v}
    + \frac{(y - x)(z - x)}{y + z - x}\,\frac{y^{-1} + z^{-1}}{x},
\]
so any long diagonal term reaching both new endpoints is paid once, while shorter fluctuations require two increments; moreover, diagonal energy differences on an enlarged interval require only one exterior spin projection pattern.

In the Schrieffer--Wolff step~\cite{Schrieffer1966,Bravyi2011}, antisymmetrizing the inverted fast terms yields the real skew-symmetric, magnetization-commuting generator \(K_k = (B_k - B_k^\top)/2\), achieving exact first-order cancellation against the full accumulated diagonal Hamiltonian:
\begin{equation}\label{eq:stage-cancel}
  \bigl[K_k,\, H_k^{\mathrm{diag}}\bigr] = -V_k^{\mathrm{fast}},
  \qquad
  K_k^\top = -K_k,
  \qquad
  [K_k, M_m^z] = 0.
\end{equation}
Conjugating by \(\ee^{-K_k}\) (so that \((\ee^{-K_k})^\top H \ee^{-K_k} = \ee^{K_k} H \ee^{-K_k} = H + [K_k, H] + \cdots\), canceling \(V_k^{\mathrm{fast}}\) at first order) via the adjoint series truncated at arbitrary degree \(N\) separates diagonal gains from remaining off-diagonal terms, propagating the weighted norm bound and all resonance histories to stage \(k+1\) with exponentially decaying remainder and truncation bounds.

For a finite composition \(U = \ee^{-K_0} \cdots \ee^{-K_{N_{\mathrm{rot}}-1}}\) of stage rotations on a block \([x, x+m)\) whose generators \(K_k = \sum_I K_{k,I}\) satisfy the cumulative exponentially weighted site-mass bound \(\sum_{k=0}^{N_{\mathrm{rot}}-1} \sup_i \sum_{I \ni i} \ee^{b\,\mathrm{width}(I)} \norm{K_{k,I}} \le 1/8\), comparing the full conjugation \(U^\top A U\) of an operator \(A\) supported on \([l, r] \cap [x, x+m)\) against the flow \(V\) obtained by trimming all generator pieces outside the \(n\)-enlarged interval \([l - n, r + n] \cap [x, x+m)\) yields, by strong induction on \(n\),
\begin{equation}\label{eq:close-local}
  \exists\, Y \text{ supported on } [l-n, r+n] \cap [x, x+m):
  \quad
  \norm{Y} \le \norm{A},
  \quad
  \norm{U^\top A U - Y} \le \tfrac{1}{2}\ee^{-b(n+1)}\norm{A},
\end{equation}
with decay rate \(b = 28\lambda_0 = 7\lambda/16\), and identically for \(U^\top\). Since the orthogonal group on \(\R^{2^m}\) is compact, taking \(\limsup_i E_{\mathrm{good}}(O_i)\), with a resonance assignment \(O_i\) chosen separately for each precision \(2^{-i}\), and extracting a convergent subsequence of finite-stage rotations passes exact diagonalization, magnetization conservation, and~\eqref{eq:close-local} to the limit. Rescaling back by \(W\) yields the physical-unit block diagonalization result below.

\begin{proposition}[Unconditional local block diagonalization]\label{prop:diag}
Assume \(J\Delta \ne 0\) and \(W \ge g\ee^{4096}\), with \(a = \ee^{-\lambda/512}\) and \(b = 7\lambda/16\). For every block length \(m > 0\), there exists a measurable event \(E_m \subseteq [-W, W]^m\) such that
\begin{equation}\label{eq:diag-prob}
  \Prob_W\bigl(h_{[0,m)} \in E_m\bigr) \ge \ee^{-a m},
\end{equation}
and whenever \(h_{[x, x+m)} \in E_m\) for an embedded block \([x, x+m) \subseteq [0, L)\), there exists a real orthogonal matrix \(U \in \Op(L)\) supported on \([x, x+m)\) such that \([U, M_{x, x+m}^z] = 0\), \(U^\top H_{x, x+m} U\) is diagonal in the computational basis (and hence so is \(U^\top M_{x, x+m}^z U\)), and both \(U\) and \(U^\top\) satisfy the exponential quasi-locality bound~\eqref{eq:close-local} at rate \(b\).
\end{proposition}

\section{Waiting-Time Polarizations and Vanishing Transport}\label{sec:upper}

We now combine the variational inequality~\eqref{eq:trial-bound}, the uniform block variance bound (Theorem~\ref{thm:thermal-var}), and the local block diagonalization (Proposition~\ref{prop:diag}) to prove parts~(2) and~(3) of Theorem~\ref{thm:main}.

\subsection{Cut correctors and waiting times}\label{subsec:waiting}

Fix a block length \(m \ge 10\) and tile a chain of length \(L = n m\) by disjoint blocks \(I_i = [i m, (i+1)m)\) (\(0 \le i < n\)), each with central cut \(k_i = i m + \lfloor m/2 \rfloor\). Say that block \(i\) is \emph{good} (\(G_i\)) if \(h_{[i m, (i+1)m)} \in E_m\) from Proposition~\ref{prop:diag}, so that the events \((G_i)_{i \ge 0}\) are i.i.d.\ with probability \(p = \Prob_W(E_m) \ge \ee^{-a m}\).

\begin{lemma}[Midpoint cut corrector]\label{lem:cut}
Under the hypotheses of Proposition~\ref{prop:diag}, set \(\Lambda_0 = \tfrac{1}{2} + \sigma\) and \(C_0 = (2 + 2g + 16 g \ee^{2b})\,\Lambda_0 > 0\). For every field sequence \(h\) obeying \(\sup_x \abs{h_x} \le W\), every \(m \ge 4\), every unit direction \(u^2 + v^2 = 1\), and every block \(I_i = [i m, (i+1)m) \subseteq [0, L)\), there exists an operator \(B_{k_i} \in \Op(L)\) such that both \(B_{k_i}\) and the residual \(A_{k_i} - [H_L, B_{k_i}]\) are supported on the enlarged block \(S_i = \{x : i m \le x + 1 \text{ and } x \le i m + m\}\), \(\norm{B_{k_i}} \le C_0 m\), and
\begin{equation}\label{eq:cut-leak}
  \norm{A_{k_i} - [H_L, B_{k_i}]} \le
  \begin{cases}
    C_0\, m\,\ee^{-b m / 2}, & \text{if } G_i \text{ holds},\\
    C_0, & \text{if } G_i \text{ fails}.
  \end{cases}
\end{equation}
\end{lemma}

\begin{proof}
If \(G_i\) fails, set \(B_{k_i} = 0\); the local cut current \(A_{k_i}\) is supported on \(\{k_i - 2, \dots, k_i + 1\} \subseteq S_i\) and satisfies \(\norm{A_{k_i}} \le C_0\) (using \(\sup_x \abs{h_x} \le W\)). If \(G_i\) holds, let \(U\) be the orthogonal rotation on \(I_i\) from Proposition~\ref{prop:diag}, and let \(\mathcal{D}_U(X) = U \operatorname{diag}(U^\top X U) U^\top\) denote dephasing in the rotated eigenbasis of \(H_{i m, (i+1)m}\). Split the block charge \(Q_{I_i} = u M_{I_i}^z + v H_{I_i}\) at \(k_i\) into left and right pieces \(Q_l + Q_r = Q_{I_i}\) with \(A_{k_i} = [H_{I_i}, Q_l]\), and set \(B_{k_i} = Q_l - \mathcal{D}_U(Q_l)\). Because \(U\) diagonalizes both \(H_{I_i}\) and \(M_{I_i}^z\), we have \(\mathcal{D}_U(Q_l) + \mathcal{D}_U(Q_r) = Q_l + Q_r\) and \([H_{I_i}, \mathcal{D}_U(Q_l)] = 0\). Applying~\eqref{eq:corrected-cut} with boundary bonds \(h_{i m - 1, i m}\) and \(h_{(i+1)m - 1, (i+1)m}\) yields
\[
  A_{k_i} - [H_L, B_{k_i}]
  = \bigl[h_{(i+1)m - 1, (i+1)m},\, \mathcal{D}_U(Q_l)\bigr]
    - \bigl[h_{i m - 1, i m},\, \mathcal{D}_U(Q_r)\bigr],
\]
which is supported on \(S_i\). Since \(\norm{\mathcal{D}_U(Q_l)} \le \norm{Q_l}\), we have \(\norm{B_{k_i}} \le 2\norm{Q_l} \le C_0 m\). Summing the two-sided quasi-local dephasing bound over the sites of \(Q_l\) and \(Q_r\) against the boundary bonds yields geometric series bounded by \(2\ee^{-b(\lceil m/2 \rceil - 1)}\) and \(2\ee^{-b(\lfloor m/2 \rfloor - 1)}\); since \(m \le 2(\lfloor m/2 \rfloor - 1) + 4\), each obeys \(\ee^{-b d} \le \ee^{2b}\ee^{-b m/2}\), establishing~\eqref{eq:cut-leak}.
\end{proof}

To avoid placing large cut currents on bad blocks while keeping the trial polarization variance finite, fix a cutoff \(R \in \Nat\). Let \(I_i(r) \in \{0, 1\}\) indicate that blocks \(i, i+1, \dots, i+r-1\) are all bad (\(I_i(0) = 1\)), and define the capped waiting time and cut weight:
\begin{equation}\label{eq:waiting}
  T_i = \sum_{r=0}^{R} I_i(r) \in [1, R+1],
  \qquad
  D_i = 1 + T_{i+1} - T_i.
\end{equation}
If block \(i\) is bad, then \(T_i = 1 + T_{i+1} - I_i(R+1)\), so \(D_i = I_i(R+1)\): an uncorrected bad cut carries nonzero weight \emph{only} when \(R+1\) consecutive blocks fail. Meanwhile, telescoping \(T_{i+1}^2 - T_i^2\) yields the deterministic weight bound
\begin{equation}\label{eq:load-sum}
  \sum_{i=0}^{n-1} D_i^2 \le n + 2 \sum_{i=0}^{n} T_i + (R + 1)^2.
\end{equation}
Because the events \(G_i\) are i.i.d.\ with probability \(p \ge \ee^{-a m}\), the ergodic strong law along residue classes \(\bmod (R+1)\) yields an almost-sure disorder event on which, choosing \(R\) large enough that \((1 - p)^{R+1} < \ee^{-b m}\), we eventually have for all large \(n\):
\begin{equation}\label{eq:typical-prices}
  \sum_{i=0}^{n} T_i^2 \le \frac{6 n}{p^2},
  \qquad
  \sum_{i=0}^{n-1} D_i^2 \le \frac{10 n}{p},
  \qquad
  \sum_{i=0}^{n-1} I_i(R + 1) \le \ee^{-b m} n.
\end{equation}

\subsection{Low-frequency upper bound and Einstein limits}\label{subsec:optimize}

For the chain of length \(L = n m\), define the shifted piecewise-linear ramp profile
\[
  f_x = \bigl((x + m - s_m) \bmod m\bigr) - m\, T_{\lfloor (x + m - s_m)/m \rfloor},
  \qquad s_m = \lfloor m / 2 \rfloor.
\]
Its discrete difference \(d_x = f_x + 1 - f_{x+1}\) vanishes at every site \(x\) except \(x + 1 = k_i = i m + s_m\), where \(d_{k_i - 1} = m D_i\). Thus Lemma~\ref{lem:redistribute} concentrates the entire cut sum onto the block midpoints \(k_i\):
\[
  P = \sum_{i=0}^{n-1} \Bigl(m D_i B_{k_i} - \sum_{j=0}^{m-1} f_{i m + j} Q_{i m + j}\Bigr),
  \qquad
  Z = \sum_{i=0}^{n-1} m D_i \bigl(A_{k_i} - [H_L, B_{k_i}]\bigr).
\]
Applying Theorem~\ref{thm:thermal-var} (with constant \(D_B\) uniform for \(\beta \in [0, B]\)) separately to the block correctors and residuals on enlarged blocks \(S_i\), and with block length \(1\) to the weighted site densities \(-f_x Q_x\) using \(\sum_{x=0}^{nm-1} f_x^2 \le 2 m^3 \sum_{i=0}^{n} T_i^2\), then inserting Lemma~\ref{lem:cut},~\eqref{eq:typical-prices}, and the elementary inequality \(m \le a^{-1} \ee^{a m}\) inside~\eqref{eq:trial-bound} yields, for all sufficiently large \(n\), uniformly over \(\beta \in [0, B]\), \(u^2 + v^2 = 1\), and \(y > 0\):
\begin{equation}\label{eq:finite-expense}
  F_{N_{n m}}(y)
  \le \Bigl(24 + \frac{20}{a}\Bigr) D_B C_0^2\,
      \Bigl(y^2 m^2 \ee^{2 a m} + m^3 \ee^{-(b - a) m}\Bigr).
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}(2)--(3)]
Because the event~\eqref{eq:typical-prices} holds almost surely for every fixed \(m \ge 10\) and intersects with the probability-one event of Theorem~\ref{thm:thermo} (giving one single disorder sample \(\omega\) for all \(m \ge 10\), \(\beta \ge 0\), and \((u,v)\)), sending \(n \to \infty\) along \(L = n m\) at fixed \(m \ge 10\) transfers~\eqref{eq:finite-expense} directly to the deterministic limiting measure \(N(\beta, u, v)\):
\[
  F_N(y) \le K_B\,\Bigl(y^2 m^2 \ee^{2 a m} + m^3 \ee^{-(b - a) m}\Bigr),
  \qquad K_B = \Bigl(24 + \frac{20}{a}\Bigr) D_B C_0^2.
\]
Now fix \(y \in (0, 1/2]\) and set \(X = 1 - \log y \ge 1\). Choose the \(y\)-dependent block length
\[
  m = \left\lceil \frac{2 X + \log X}{a + b} \right\rceil + 10 \ge 10.
\]
Since \(a + b \ge 1\) and \(\log X \le X - 1\), we have \(r := (2X + \log X)/(a+b) \le m \le r + 11 \le 14 X\). Using \(2 a r = \kappa(2X + \log X)\) and \((b - a) r = (1 - \kappa)(2X + \log X)\) with \(\kappa = 2a/(a+b)\) and \(s = 2 - 2\kappa\), both terms balance at the exact same power-log rate:
\[
  y^2 m^2 \ee^{2 a m} \le 14^2 \ee^{2\kappa + 22 a}\, y^s X^{2+\kappa},
  \qquad
  m^3 \ee^{-(b - a) m} \le 14^3 \ee^{-s}\, y^s X^{2+\kappa}.
\]
Hence \(F_N(y) \le C_B\, y^s (1 - \log y)^{2+\kappa}\) with \(C_B = K_B (14^2 \ee^{2\kappa + 22 a} + 14^3 \ee^{-s})\). At \(\lambda \ge 4096\), we have \(a \le \ee^{-8} < 1\) and \(b \ge 1792\), which gives \(s = 2 - 4a/(a+b) > 199/100\).

Because \(0 < \km(\beta, e) \le 1\), we have \(M \le N\) and hence \(F_M(y) \le F_N(y)\); moreover, \(\lorz(y, e) = y^2/(e^2 + y^2) \ge \tfrac{1}{2}\mathbf{1}_{[-y,y]}(e)\) implies \(\tfrac{1}{2} M([-y, y]) \le F_M(y)\), establishing~\eqref{eq:main-upper}. Since \(s > 1\), \(F_N(y)/y \to 0\) as \(y \downarrow 0\). For any finite measure \(\mu\) obeying \(F_\mu(y)/y \to 0\), we immediately obtain \(\int \frac{y}{e^2+y^2}\,\dd\mu = F_\mu(y)/y \to 0\), \(\mu([-y,y])/y \le 2 F_\mu(y)/y \to 0\), and \(\mu(\{0\}) \le \lim_{y\downarrow 0} \mu([-y,y]) = 0\), so both \(N\) and \(M\) are insulating.

For part~(3), note that at each fixed \(T \in \R\) the kernel \(K_T(e) := (T \sinc(T e/2))^2\) is bounded continuous (\(0 \le K_T(e) \le T^2\)), so weak convergence on the common event of Theorem~\ref{thm:thermo} together with Theorem~\ref{thm:finite}(4) gives \(\mathcal{A}_L(T) \to V_N(T)\) and \(V_{M_L}(T) \to V_M(T)\). For any \(T > 0\) and \(e \in \R\), combining \(K_T(e)\cdot e^2 = 4 \sin^2(Te/2) \le 4\) with \(K_T(e) \cdot T^{-2} \le 1\) yields
\begin{equation}\label{eq:time-envelope}
  K_T(e)
  \le \frac{5}{e^2 + T^{-2}}
  = 5 T^2\,\lorz(T^{-1}, e),
\end{equation}
so \(V_M(T) \le V_N(T) \le 5 T^2 F_N(1/T)\). Dividing by \(T\) gives \(V_N(T)/T \le 5 \int \frac{T^{-1}}{e^2 + T^{-2}}\,\dd N(e) \to 0\) as \(T \to \infty\) by the Abel DC limit in~\eqref{eq:intro-insulating}, and identically for \(V_M(T)/T\), proving~\eqref{eq:main-einstein}.
\end{proof}

\section{Resonant Two-Well Pairs and Gapless Absorption}\label{sec:absorption}

To show that vanishing DC transport does not arise from a zero-frequency optical gap, we prove parts~(4) and~(5) of Theorem~\ref{thm:main} on the \emph{exact same} deterministic limiting measure \(\Mhat(\beta, u, v)\) constructed in Theorem~\ref{thm:thermo}. The argument combines a reciprocal-Lorentz spectral detector (which uses the upper bound from Section~\ref{sec:upper} to control out-of-window leakage) with a microscopic two-well one-spin-wave realization of Mott's resonant-pair mechanism~\cite{Mott1968,Kirsch2003} embedded inside the full interacting chain.

\subsection{Reciprocal-Lorentz spectral detection}\label{subsec:detector}

Fix a frequency center \(\Omega_0 > 0\) and plateau half-width \(w_{\mathrm{phys}} \in (0, \Omega_0]\). For any real-valued function \(f : \R \to \R\) and operator \(Y \in \Op(L)\), define the off-window functional
\[
  \mathrm{out}_f(Y)
  = \sum_{i \ne j} \frac{p_i + p_j}{2}\,\bigl(1 - f(E_i - E_j)\bigr)\,\widetilde{Y}_{ij}^2.
\]
Take a bounded continuous window test \(f : \R \to [0, 1]\) with \(f(e) = 1\) for \(\abs{e - \Omega_0} < w_{\mathrm{phys}}\). Suppose we are given \(n\) local transition operators \(X_0, \dots, X_{n-1}\) supported on disjoint blocks \([i m, (i+1)m)\), each satisfying an approximate eigenoperator relation \([H_L, X_i] = (\Omega_0 + \tfrac{w_{\mathrm{phys}}}{2}\theta_i) X_i + R_i\) with slightly different detunings \(\abs{\theta_i} \le 1\). For any coefficient sequence \(c = (c_i)\) with \(\sup_i \abs{c_i} \le 1\), let \(Y(c) = \sum_{i=0}^{n-1} c_i X_i\) and \(R(c) = \sum_{i=0}^{n-1} c_i R_i\). For every off-diagonal pair \((i, j)\) with \(\abs{E_i - E_j - \Omega_0} \ge w_{\mathrm{phys}}\), the identity \((E_i - E_j - \Omega_0) \widetilde{Y(c)}_{ij} = \widetilde{R(c)}_{ij} + \tfrac{w_{\mathrm{phys}}}{2}\widetilde{Y(c\theta)}_{ij}\) and the scalar consequence \(w_{\mathrm{phys}}^2 y^2 \le 2 r^2 + \tfrac{1}{2} w_{\mathrm{phys}}^2 z^2\) (valid whenever \((e - \Omega_0) y = r + \tfrac{w_{\mathrm{phys}}}{2} z\) and \(\abs{e - \Omega_0} \ge w_{\mathrm{phys}}\)) yield
\[
  \mathrm{out}_f\bigl(Y(c)\bigr)
  \le \frac{2}{w_{\mathrm{phys}}^2}\,\Var_\beta\bigl(R(c)\bigr)
    + \frac{1}{2}\,\mathrm{out}_f\bigl(Y(c\theta)\bigr).
\]
Taking the supremum over all \(\sup_i \abs{c_i} \le 1\) (noting that \(\sup_i \abs{c_i \theta_i} \le 1\)) contracts the factor \(1/2\) and yields \(\mathrm{out}_f(Y(c)) \le (4/w_{\mathrm{phys}}^2)\sup_{\abs{d}\le 1} \Var_\beta(R(d))\).

To avoid paying for out-of-window current weight with the full \(O(1)\) per-site current variance, we evaluate \(\mathrm{out}_{\tilde{f}}\) on the reciprocal-Lorentz test \(\tilde{f}(e) = 1 - (1 - f(e))/\lorz(\Omega_0, e)\). For any \(b_0 > 0\) and \(a_0 \in \R\), Young's inequality applied pairwise in the energy eigenbasis (using \(\widetilde{A}_{ii} = 0\)) gives
\begin{equation}\label{eq:pay-test}
  2 a_0\,\Cov_\beta(Y, A)
  \le a_0^2 \Var_\beta(Y)
    + L \int_\R f\,\dd N_L
    + b_0\, L\, F_{N_L}(\Omega_0)
    + \frac{a_0^2}{b_0}\,\mathrm{out}_{\tilde{f}}(Y),
\end{equation}
while the scalar inequality \((e^2 + \Omega_0^2) y^2 \le 3\Omega_0^2 y^2 + 4 r^2 + w_{\mathrm{phys}}^2 z^2\) (valid whenever \((e - \Omega_0) y = r + \tfrac{w_{\mathrm{phys}}}{2} z\) and \(0 < w_{\mathrm{phys}} \le \Omega_0\)) combines with the preceding contraction estimate to bound the penalized out-of-window weight by
\begin{equation}\label{eq:pay-contraction}
  \mathrm{out}_{\tilde{f}}\bigl(Y(1)\bigr)
  \le \frac{20}{w_{\mathrm{phys}}^2} \sup_{\abs{d}\le 1} \Var_\beta\bigl(R(d)\bigr).
\end{equation}

\begin{lemma}[Reciprocal-Lorentz spectral lower bound]\label{lem:reception}
Fix an integer \(m \ge 1\) and real numbers \(W > 0\), \(\beta \ge 0\), \(y_{\mathrm{sig}} > 0\), \(u^2 + v^2 = 1\), \(x \in (0, 1)\), \(w \in (0, x/4]\), and physical plateau half-width \(w_{\mathrm{phys}} \in (0, W w/2]\). Let \(N\) be a deterministic limiting family as in Theorem~\ref{thm:thermo}, and suppose \(F_{N(\beta, u/W, v/W^2)}(W x) < C_{\mathrm{lor}}\) and Theorem~\ref{thm:thermal-var} holds with constant \(D > 0\). Suppose there exists a measurable resonant-block event \(S_m \subseteq [-W, W]^m\) with probability \(\Prob_W(S_m) \ge 2 P_{\mathrm{blk}} m\) (\(P_{\mathrm{blk}} > 0\)) such that whenever \(h_{[s_0, s_0+m)} \in S_m\) inside any bounded exterior \(\sup_j \abs{h_j} \le W\), there exist a local operator \(X_{\mathrm{tr}}\) supported on \([s_0, s_0+m)\) (\(\norm{X_{\mathrm{tr}}} \le 1\)), detuning \(\abs{\theta} \le 1\), and scale \(Q \ge q_{\mathrm{var}} > 0\) obeying \(\Var_\beta(X_{\mathrm{tr}}) \le Q\), \(\norm{[H_L, X_{\mathrm{tr}}] - (W x + \tfrac{w_{\mathrm{phys}}}{2}\theta) X_{\mathrm{tr}}} \le \delta\), \(\Cov_\beta(X_{\mathrm{tr}}, A(u/W, v/W^2)) \ge y_{\mathrm{sig}} Q\), and exterior covariance \(\abs{\Cov_\beta(X_{\mathrm{tr}}, Y)} \le Q^2 \norm{Y}\) for every \(Y\) disjoint from \([s_0, s_0+m)\). If the leakage condition
\begin{equation}\label{eq:leakage-cond}
  16\, C_{\mathrm{lor}}\,\frac{20 D \delta^2}{w_{\mathrm{phys}}^2}
  \le y_{\mathrm{sig}}^2\, q_{\mathrm{var}}^2\, P_{\mathrm{blk}}
\end{equation}
holds and \(r_{\mathrm{km}} > 0\) satisfies \(\km(\beta, e) \ge r_{\mathrm{km}}\) on \([-2W, 2W]\), then
\begin{equation}\label{eq:reception}
  \Mhat(\beta, u, v)\bigl((x - w, x + w)\bigr)
  \ge \frac{r_{\mathrm{km}}\, y_{\mathrm{sig}}^2\, q_{\mathrm{var}}\, P_{\mathrm{blk}}}{2\, R_{\mathrm{cov}}(M_{\mathrm{st}}(\beta))},
\end{equation}
where \(R_{\mathrm{cov}}(M_{\mathrm{st}}) := 1 + 2\sum_{d=0}^{\infty} \sqrt{\phi_{M_{\mathrm{st}}}(d)} > 0\).
\end{lemma}

\begin{proof}
Because \(N\) is already deterministic on a probability-one event, intersecting that event with the strong law for the empirical frequency of disjoint blocks lying in \(S_m\) selects a typical sample \(h\) (which may depend on \((x, w)\)) along chains \(L = n m\) with at least \(P_{\mathrm{blk}} L\) successful blocks (writing \(z_i = \mathbf{1}_{S_m}(h_{[i m, (i+1)m)})\)) and \(F_{N_L}(W x) \le C_{\mathrm{lor}}\) eventually. Summing \(X_i\) over successful blocks, Theorem~\ref{thm:thermal-var} bounds \(\Var_\beta(R(d)) \le D \delta^2 \sum z_i\), while thermal clustering plus the exterior covariance bound gives \(\Var_\beta(Y(1)) \le R_{\mathrm{cov}}(M_{\mathrm{st}}(\beta)) \sum Q_i\). Choosing \(a_0 = y_{\mathrm{sig}} / R_{\mathrm{cov}}(M_{\mathrm{st}}(\beta))\) and \(b_0 = a_0 y_{\mathrm{sig}} q_{\mathrm{var}} P_{\mathrm{blk}} / (4 C_{\mathrm{lor}})\) in~\eqref{eq:pay-test}--\eqref{eq:pay-contraction} using~\eqref{eq:leakage-cond} yields \(\int f\,\dd N_L \ge y_{\mathrm{sig}}^2 q_{\mathrm{var}} P_{\mathrm{blk}} / (2 R_{\mathrm{cov}}(M_{\mathrm{st}}(\beta)))\) for the piecewise-linear bump \(f(e) = \min(1, \max(0, 2 - \abs{e - W x}/w_{\mathrm{phys}}))\), which satisfies \(0 \le f \le \mathbf{1}_{(W(x-w), W(x+w))}\) (and \((W(x-w), W(x+w)) \subseteq [-2W, 2W]\)). Passing to \(n \to \infty\) and multiplying by \(r_{\mathrm{km}}\) gives~\eqref{eq:reception}.
\end{proof}

Crucially, by part~(2) of Theorem~\ref{thm:main} (already proved in Section~\ref{sec:upper}) and quadratic homogeneity of \(F_N\) in \((u, v)\), there exists a \(\beta\)-independent \(z_0 > 0\) such that for every \(B \ge 0\) there is \(C_B' > 0\) obeying \(F_{N(\beta, u/W, v/W^2)}(W x) < C_B' x^{19/10}\) uniformly for all \(\beta \in [0, B]\), \(u^2 + v^2 = 1\), and \(x \in (0, z_0)\). Because \(19/10\) is nearly \(2\), paying with \(C_{\mathrm{lor}} = C_B' x^{19/10}\) cancels almost the entire \(x^2\) factor in~\eqref{eq:leakage-cond}.

\subsection{Screened resonant two-well blocks}\label{subsec:doublets}

For integers \(k \ge 1\) and \(d \ge 8\), consider a resonant block of length \(m = 20 k + d + 11\) (Figure~\ref{fig:slot}(a)):
\begin{itemize}
  \item two single-site thermal buffers at relative positions \(0\) and \(m - 1\);
  \item two flanking screening intervals of equal length \(g_0 = 10 k + 4\), occupying \([1, l)\) and \([c_0, m - 1)\), where \(l = 1 + g_0\), \(r = l + d\), and \(c_0 = r + 1\);
  \item an active inner core \([p, q)\) with \(p = l - 2k\) and \(q = c_0 + 2k\), enclosing two tunable wells at sites \(l\) and \(r\) separated by \(d\) inside an all-down background.
\end{itemize}
All sites inside the block except the two wells \(l, r\) (including both single-site buffers) are conditioned to carry positive normalized fields \(h_j / W \in [1/20, 1]\) (event probability \(19/40\) per site), while the two screening blocks are required to fall inside the good diagonalization event \(A\) obtained from the normalized-field construction of Section~\ref{sec:diag} applied to the conditioned law on \([1/20, 1]\) (which still obeys~\eqref{eq:thin}, giving probability at least \(\ee^{-a g_0}\) per screening block).

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.97cm,y=0.98cm,>=Stealth,line cap=round,line join=round]
\node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (0.10,5.16) {(a)};
\node[anchor=west,font=\scriptsize\bfseries,text=subgray] at (0.68,5.03)
  {Resonant block layout (\(m = 20k + d + 11\))};

\fill[xxzbluefill] (0.68,2.85) rectangle (2.78,3.85);
\fill[xxzpurplefill] (2.78,2.85) rectangle (6.08,3.85);
\fill[xxzbluefill] (6.08,2.85) rectangle (8.18,3.85);

\draw[subgray!85,line width=0.65pt] (0.30,2.85) rectangle (8.56,3.85);
\draw[subgray!65,line width=0.55pt] (0.68,2.85) -- (0.68,3.85);
\draw[subgray!65,line width=0.55pt] (2.78,2.85) -- (2.78,3.85);
\draw[subgray!65,line width=0.55pt] (6.08,2.85) -- (6.08,3.85);
\draw[subgray!65,line width=0.55pt] (8.18,2.85) -- (8.18,3.85);

\draw[xxzpurple,densely dashed,line width=0.7pt] (2.04,2.54) -- (2.04,3.85);
\draw[xxzpurple,densely dashed,line width=0.7pt] (6.82,2.54) -- (6.82,3.85);
\node[below=1pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=xxzpurple] at (2.04,2.54) {\(p\)};
\node[below=1pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=xxzpurple] at (6.82,2.54) {\(q\)};

\draw[subgray!45,densely dotted,line width=0.5pt] (0.30,3.32) -- (8.56,3.32);

\foreach \sx/\ht in {0.49/0.29,
                     0.90/0.30, 1.20/0.24, 1.50/0.36, 1.80/0.28, 2.26/0.32, 2.54/0.25,
                     3.60/0.34, 3.96/0.27, 4.34/0.38, 4.72/0.26, 5.10/0.35, 5.40/0.29,
                     6.32/0.31, 6.60/0.24, 7.08/0.37, 7.38/0.26, 7.68/0.33, 7.96/0.28,
                     8.37/0.31} {
  \draw[subgray!80,line width=0.9pt] (\sx,3.32) -- (\sx,{3.32+\ht});
}

\draw[xxzorange,line width=1.6pt] (3.06,3.32) -- (3.06,2.92);
\fill[xxzorange] (3.06,2.92) circle (1.95pt);
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=xxzorange] at (3.06,2.82) {\(l\)};

\draw[xxzorange,line width=1.6pt] (5.80,3.32) -- (5.80,2.96);
\fill[xxzorange] (5.80,2.96) circle (1.95pt);
\node[below=1.5pt,font=\fontsize{6.4pt}{7pt}\selectfont,text=xxzorange] at (5.80,2.82) {\(r\)};

\node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (0.49,2.60) {Buf};
\node[font=\fontsize{6.0pt}{6.8pt}\selectfont,text=subgray] at (8.37,2.60) {Buf};
\node[above=3pt,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzblue] at (1.73,3.85)
  {Screen \(X\) (\(10k{+}4\))};
\node[above=3pt,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzblue] at (7.13,3.85)
  {Screen \(Z\) (\(10k{+}4\))};
\node[above=3pt,font=\fontsize{6.1pt}{7.0pt}\selectfont,text=xxzpurple] at (4.43,3.85)
  {All-down \(Y\) (\(d{+}1\))};

\draw[xxzpurple,<->,line width=0.65pt] (3.10,2.38) -- (5.76,2.38);
\node[below=1.5pt,font=\fontsize{6.2pt}{7.2pt}\selectfont,text=xxzpurple] at (4.43,2.38)
  {Separation \(d \ge 8\) (\(t_{\mathrm{hop}}^d \le x/256\))};

\draw[subgray,<->,line width=0.55pt] (2.04,1.64) -- (6.82,1.64);
\node[below=1.5pt,font=\fontsize{6.1pt}{7.1pt}\selectfont,text=subgray] at (4.43,1.64)
  {Active one-magnon core \([p, q)\): margin \(2k\) per side};

\node[anchor=north,font=\fontsize{5.8pt}{6.8pt}\selectfont,text=xxzorange,align=center]
  at (2.40,1.08) {Left well \(l\): \(\pm 10^{-3}W\)\\[-0.5pt]of \(-0.993W\) or \(-0.973W\)};
\node[anchor=north,font=\fontsize{5.8pt}{6.8pt}\selectfont,text=xxzorange,align=center]
  at (6.75,1.08) {Right well \(r\):\\[-0.5pt]tuned width \(Ww/8\)};

\begin{scope}
  \clip (10.20,1.05) rectangle (15.70,5.15);

  \fill[xxzpurplefill] (10.53,1.05) rectangle (13.81,4.25);

  \fill[xxzbluefill] (12.17,1.05) -- (15.45,1.05) -- (15.45,2.65) -- cycle;
  \draw[xxzblue,line width=0.95pt] (12.17,1.05) -- (15.45,2.65);
  \draw[xxzblue,densely dashed,line width=0.75pt] (15.45,1.05) -- (15.45,2.65);

  \draw[xxzpurple,line width=0.85pt] (10.53,1.05) -- (10.53,4.25) -- (13.81,4.25) -- (13.81,1.05);
  \draw[subgray!70,densely dotted,line width=0.6pt] (12.17,1.05) -- (12.17,5.15);

  \fill[xxzorange] (10.940,3.546) circle (2.0pt);
  \fill[white] (13.400,3.546) circle (2.0pt);
  \draw[xxzorange,line width=0.8pt] (13.400,3.546) circle (2.0pt);
  \fill[xxzblue] (14.040,1.362) circle (2.0pt);

  \draw[xxzorange,densely dashed,->,line width=0.75pt] (11.06,3.546) -- (13.28,3.546);
  \draw[xxzblue,->,line width=0.75pt] (13.43,3.43) -- (14.01,1.48);

  \node[above=2pt,font=\fontsize{6.0pt}{6.8pt}\selectfont,text=xxzorange] at (11.55,3.58)
    {reflect};
  \node[anchor=west,font=\fontsize{5.5pt}{6.4pt}\selectfont,text=xxzblue,align=left] at (13.94,3.30)
    {shift\\[-1pt]\((\abs{x}{+}\frac{w}{2},\frac{w}{8})\)};
  \node[anchor=south,font=\fontsize{5.3pt}{6.3pt}\selectfont,text=xxzpurple] at (11.35,1.22)
    {\([-z,z] \times (0,z]\)};
  \node[anchor=south,font=\fontsize{5.8pt}{6.6pt}\selectfont,text=xxzblue,rotate=26.2] at (14.66,2.30)
    {\(w = x/4\)};

  \node[anchor=north west,font=\footnotesize\bfseries,inner sep=0pt] at (10.35,5.00) {(b)};
  \node[anchor=north east,font=\fontsize{5.7pt}{6.7pt}\selectfont,text=subgray] at (15.56,5.00)
    {Outside stated range};
\end{scope}

\draw[black,line width=0.7pt] (10.20,1.05) rectangle (15.70,5.15);
\foreach \val/\lbl in {-1/{-z}, 0/{0}, 1/{z}, 2/{x_0}} {
  \pgfmathsetmacro{\tx}{12.17 + \val*1.64}
  \draw[black,line width=0.55pt] (\tx,1.05) -- (\tx,1.16);
  \draw[black,line width=0.55pt] (\tx,5.15) -- (\tx,5.04);
  \node[below=2pt,font=\scriptsize] at (\tx,1.05) {\(\lbl\)};
}
\foreach \val in {-0.5, 0.5, 1.5} {
  \pgfmathsetmacro{\tx}{12.17 + \val*1.64}
  \draw[black,line width=0.45pt] (\tx,1.05) -- (\tx,1.11);
  \draw[black,line width=0.45pt] (\tx,5.15) -- (\tx,5.09);
}
\foreach \val/\lbl in {0/{0}, 0.5/{z/2}, 1/{z}} {
  \pgfmathsetmacro{\ty}{1.05 + \val*3.20}
  \draw[black,line width=0.55pt] (10.20,\ty) -- (10.31,\ty);
  \draw[black,line width=0.55pt] (15.70,\ty) -- (15.59,\ty);
  \node[left=2pt,font=\scriptsize] at (10.20,\ty) {\(\lbl\)};
}
\foreach \val in {0.25, 0.75} {
  \pgfmathsetmacro{\ty}{1.05 + \val*3.20}
  \draw[black,line width=0.45pt] (10.20,\ty) -- (10.26,\ty);
  \draw[black,line width=0.45pt] (15.70,\ty) -- (15.64,\ty);
}
\node[font=\footnotesize] at (12.95,0.44) {Window center \(x\)};
\node[rotate=90,font=\footnotesize] at (9.32,3.10) {Half-width \(w\)};
\end{tikzpicture}
\caption{Microscopic resonant block and two-sided frequency widening for the absorption lower bounds (Section~\ref{sec:absorption}).
\textbf{(a)} Block layout of length \(m = 20k + d + 11\): single-site thermal buffers flank two independently diagonalized screening blocks of length \(10k+4\) carrying screened projectors \(X\) and \(Z\), which isolate the central all-down block \(Y\) around two tunable negative wells \(l, r\) separated by \(d \ge 8\); all \(m - 2\) non-well sites (including the two end buffers) carry positive background fields \(h_j \ge W/20\).
\textbf{(b)} Reduction from arbitrary two-sided windows \((x - w, x + w)\) on \([-z, z] \times (0, z]\) (\(z = x_0/2\), shaded violet) to the positive-frequency direct wedge \(0 < x < x_0 = 2z\), \(0 < w \le x/4\) (shaded blue) via reflection symmetry of \(\Mhat\) (sending \((x, w) \mapsto (\abs{x}, w)\)) and containment of the shifted positive subwindow \((\abs{x} + w/2 - w/8,\, \abs{x} + w/2 + w/8) \subset (\abs{x} - w, \abs{x} + w)\).}
\label{fig:slot}
\end{figure}

Four estimates convert a resonant block starting at site \(s_0\) into an admissible local transition operator for Lemma~\ref{lem:reception}:

\begin{enumerate}
  \item \emph{Thermal vacuum population.} On any finite interval where all fields obey \(h_j \ge -W\) and all sites except at most two wells satisfy \(h_j \ge 4g\) (note \(W/20 \ge 4g\) for \(\lambda \ge 4096\)), evaluating the eigenvalue equation at a computational configuration of maximal eigenvector amplitude shows that every eigenvalue across all magnetization sectors lies at least \(E_{\mathrm{vac}} - 6W\), where \(E_{\mathrm{vac}}\) is the energy of the all-down configuration. Applying this isolated-box vacuum weight \(\ge \ee^{-6\beta W} 2^{-(m-2)}\) on the interior interval \([s_0+1, s_0+m-1)\) of length \(m - 2\) and performing two multiplicative Gram cut-mass comparisons (each losing a factor \(M_{\mathrm{st}}(\beta)^{-4}\)) yields, uniformly in arbitrary bounded exterior fields \(\sup_j \abs{h_j} \le W\),
  \begin{equation}\label{eq:local-pop}
    \bigl\langle V_{[s_0+1, s_0+m-1)} \bigr\rangle_\beta
    \ge \frac{c_{\mathrm{vac}}(\beta)}{2^{m-2}},
    \qquad
    c_{\mathrm{vac}}(\beta) = M_{\mathrm{st}}(\beta)^{-8}\,\ee^{-6\beta W},
  \end{equation}
  where \(V_I\) denotes the orthogonal projection onto the all-down state on \(I\).
  \item \emph{Screened flanking projector.} On the left and right screening blocks \([s_0+1, s_0+l)\) and \([s_0+c_0, s_0+m-1)\), screening the inner vacuum projections inside the rotated eigenbases of the two flanking rotations \(U_L, U_R\) produces symmetric contractions \(X, Z\) commuting with their respective block Hamiltonians. Multiplying by the central vacuum projector \(Y = V_{[s_0+l, s_0+c_0)}\) forms \(P = X Y Z\) supported on \([s_0+1, s_0+m-1)\), which fixes \(V_{[s_0+1, s_0+m-1)}\) and satisfies, with \(\varepsilon_k = \ee^{-b(4k)} = \ee^{-(7/4)\lambda k}\),
  \begin{equation}\label{eq:seal}
    \norm{V_{[s_0+p-2, s_0+q+2)} P - P} \le 2\varepsilon_k,
    \qquad
    \norm{[H_L, P]} \le 18 g\,\varepsilon_k.
  \end{equation}
  \item \emph{One-spin-wave doublet and positive covariance.} Let \(F_j\) be the single-spin flip operator at site \(j\). Acting on the core vacuum projector \(V_{\mathrm{core}} = V_{[s_0+p-1, s_0+q+1)}\), the interacting XXZ Hamiltonian reduces \emph{exactly} to a tridiagonal one-magnon difference operator:
  \begin{equation}\label{eq:one-magnon}
    [H_L, F_j] V_{\mathrm{core}}
    = (h_j - \Delta) F_j V_{\mathrm{core}}
      + \frac{J}{2}(F_{j-1} + F_{j+1}) V_{\mathrm{core}}
    \qquad (j \in [s_0+p, s_0+q)).
  \end{equation}
  Take two tuned dimensionless Dirichlet eigenprofiles \(\varphi_1, \varphi_2\) on \([p, q)\) (extended by zero outside \([p, q)\)) with hopping \(-t_{\mathrm{hop}}\) and potential \((h_{s_0+j} - \Delta)/W\), distinct eigenvalues \(e_1 > e_2\) in \([-0.999, -0.96]\), \(\sum_{j=p}^{q-1} \abs{\varphi_{\nu,j}} \le 8\), and endpoint control \(\max(\abs{\varphi_{\nu,p}}, \abs{\varphi_{\nu,q-1}}) \le 2 t_{\mathrm{hop}}^{2k}\). Whenever \(t_{\mathrm{hop}}^{2k} \le \varepsilon_k\), embedding them on \([s_0+p, s_0+q)\) via the gauge-rescaled physical profiles \(\tilde{\varphi}_{\nu, s_0+j} = \gamma_J^j \varphi_{\nu,j} / 8\) (\(\gamma_J = 1\) if \(J \le 0\), \(-1\) if \(J > 0\)) gives \(\sum_j \abs{\tilde{\varphi}_{\nu,j}} \le 1\), boundary amplitudes \(\le \varepsilon_k\), and physical energies \(E_\nu = W e_\nu\). Form the creation operators \(C_\nu = (\sum_j \tilde{\varphi}_{\nu,j} F_j) V_{\mathrm{core}} P\) (\(\nu \in \{1, 2\}\)) and transition operator \(C_1 C_2^\top\). Because \(C_1^\top C_2 = 0\), the local polarization matrix element against \(\Pi_{s_0} = \sum_{j=s_0}^{s_0+m-1} (s_0 - j) Q_j(u/W, v/W^2)\) evaluates exactly as
  \begin{equation}\label{eq:dipole-exact}
    \langle C_1^\top \Pi_{s_0} C_2 \rangle_\beta
    = d_\Pi\,\langle P^\top V_{\mathrm{core}} P \rangle_\beta,
    \quad
    d_\Pi := \Bigl(\frac{u}{W} + \frac{v}{W^2}\,\frac{E_1 + E_2}{2}\Bigr)
      \sum_{j=s_0+p}^{s_0+q-1} (s_0 - j) \tilde{\varphi}_{1,j} \tilde{\varphi}_{2,j}.
  \end{equation}
  With \(R = R(W, \beta) := 1 + \ee^{\beta W} + 2\beta(1 + \ee^{\beta W})\) and \(\varepsilon_{\mathrm{mode}} = 28 g \varepsilon_k\), comparing the mode covariance against the dipole identity~\eqref{eq:dipole-exact} yields \(\abs{\Cov_\beta(C_1 C_2^\top, \Pi_{s_0}) - \tfrac{1}{2}(\ee^{-\beta E_1} + \ee^{-\beta E_2})\langle C_1^\top \Pi_{s_0} C_2 \rangle_\beta} \le 3 R \varepsilon_{\mathrm{mode}} \norm{\Pi_{s_0}}\). For the tuned pair and screening depth satisfying the admissibility conditions verified in the proof of Theorem~\ref{thm:main}(4)--(5) below, the tolerance and signal inequalities give \(4 R \varepsilon_{\mathrm{mode}} \le Q^2\) at scale \(Q = 3 R \langle P^\top V_{\mathrm{core}} P \rangle_\beta\) and \(6 R y_{\mathrm{sig}} \le \abs{E_1 - E_2}\abs{d_\Pi}\). This gives exterior covariance control \(\abs{\Cov_\beta(C_1 C_2^\top, Y_{\mathrm{ext}})} \le Q^2 \norm{Y_{\mathrm{ext}}}\) for every \(Y_{\mathrm{ext}}\) supported outside \([s_0, s_0 + m)\), and choosing the sign \(X_{\mathrm{tr}} = \pm C_1 C_2^\top\) yields \(\Cov_\beta(X_{\mathrm{tr}}, A(u/W, v/W^2)) \ge y_{\mathrm{sig}} Q\) with eigenoperator residual \(\delta = 56 g \varepsilon_k\).
  \item \emph{Two-well tuning and measurable block probability.} Write \(t_{\mathrm{hop}} = \abs{J}/(2W)\) and restrict to \(0 < x < \min(z_0, 10^{-4}, t_{\mathrm{hop}}^7)\). Choose \(d \ge 8\) as the smallest integer with \(t_{\mathrm{hop}}^d \le x / 256\); because \(x < t_{\mathrm{hop}}^7\), minimality guarantees the two-sided bound \(t_{\mathrm{hop}} x / 256 \le t_{\mathrm{hop}}^d \le x / 256\). Eliminating all non-well sites in~\eqref{eq:one-magnon} via the positive-background Green's function reduces the dimensionless eigenvalue equation to a \(2 \times 2\) determinant \(A(e) B(z_{\mathrm{det}}, e) - \tau_{\to}(e)\tau_{\leftarrow}(e) = 0\). For any unit direction \(u^2 + v^2 = 1\), at least one target level \(c \in \{-0.993, -0.973\}\) obeys \(\abs{u + v c} \ge 1/200\); conditioning \(\abs{h_{s_0+l}/W - c} \le 10^{-3}\) keeps the shifted potential \((h_{s_0+l} - \Delta)/W\) within \(2 \times 10^{-3}\) of \(c\) and guarantees \(\abs{u + v(E_1 + E_2)/(2W)} \ge 1/500\). By the intermediate value theorem and a \(4\)-Lipschitz estimate on the level spacing as a function of the right-well detuning, there exists a right-well interval of normalized width \(w/8\) (physical width \(W w / 8\)) on which \((E_1 - E_2)/W \in [x - w/4, x + w/4]\) and the dimensionless overlap obeys \(\abs{\sum_{j=p}^{q-1} (-j) \varphi_{1,j} \varphi_{2,j}} \ge t_{\mathrm{hop}} 2^{-d} / 3072\), giving an embedded physical overlap lower bound \(t_{\mathrm{hop}} 2^{-d} / 196608\) after the \(1/64\) gauge-rescaling factor. Compact projection proves measurability of the successful-field set without measurable eigenvector selection, and single-coordinate resampling at \(l\) and \(r\) gives probability
  \begin{equation}\label{eq:slot-prob}
    \Prob_W(S_m) \ge \frac{w}{16000}\left(\frac{19}{40}\right)^{m} \ee^{-2 a g_0}.
  \end{equation}
\end{enumerate}

\subsection{Two-sided lower bounds and neighborhood support}\label{subsec:gapless}

We now choose the screening depth \(k\) as a function of \(w\) and close parts~(4) and~(5) of Theorem~\ref{thm:main}.

\begin{proof}[Proof of Theorem~\ref{thm:main}(4)--(5)]
Fix \(B \ge 0\). Let \(x_0 = \min(z_0,\, 10^{-4},\, t_{\mathrm{hop}}^7) \in (0, 1]\) (independent of \(\beta\) and \(B\)), where \(z_0\) is the threshold from \(F_N(W x) < C_B' x^{19/10}\). Because \(M_{\mathrm{st}}(\beta)\) is monotone nondecreasing in \(\beta\) and \(c_{\mathrm{vac}}(\beta)\) is nonincreasing on \([0, B]\), there exists \(K_B \ge 1\) depending only on \((J, \Delta, W, B)\) such that for every \(\beta \in [0, B]\), every \(x \in (0, x_0)\), and every \(w \in (0, x/4]\), choosing the exact integer screening depth
\[
  k = \left\lceil -\frac{\log w}{\lambda} \right\rceil + K_B
\]
guarantees both \(k \le -\log w / \lambda + K_B + 1\) and \(\ee^{-\lambda k} \le w / 64\), which implies \(t_{\mathrm{hop}}^k \le \ee^{-\lambda k} \le x/256\) and hence \(d \le k\) and \(m \le 21 k + 11\), together with the block admissibility, probability, and leakage inequalities of Lemma~\ref{lem:reception} at the explicit parameter scales
\[
  y_{\mathrm{sig}} = x\,\ee^{-(3/4)k},
  \qquad
  q_{\mathrm{var}} = \ee^{-15 k},
  \qquad
  P_{\mathrm{blk}} = w\,\ee^{-16 k},
\]
and physical plateau half-width \(w_{\mathrm{phys}} = W w / 2\). Notice that
\[
  y_{\mathrm{sig}}^2\, q_{\mathrm{var}}\, P_{\mathrm{blk}}
  = x^2 w\,\exp\!\Bigl(-\bigl(\tfrac{3}{2} + 15 + 16\bigr) k\Bigr)
  = x^2 w\,\ee^{-(65/2) k}
  \ge \ee^{-(65/2)(K_B + 1)}\, w^{1 + 32.5/\lambda}\, x^2.
\]
Using the uniform lower bound \(r_{\mathrm{km}}(B) > 0\) on \(\km(\beta, e)\) for \(\beta \in [0, B]\) and \(\abs{e} \le 2W\) together with the proved comparison \(R_{\mathrm{cov}}(M_{\mathrm{st}}(\beta)) \le 8 R_{\mathrm{cov}}(M_{\mathrm{st}}(B))\) on \([0, B]\), Lemma~\ref{lem:reception} yields a constant \(\tilde{c}_B > 0\) (absorbing the factor \(8\)) such that for all \(\beta \in [0, B]\), \(u^2 + v^2 = 1\), \(x \in (0, x_0)\), and \(w \in (0, x/4]\):
\begin{equation}\label{eq:compact-abs}
  \Mhat(\beta, u, v)\bigl((x - w, x + w)\bigr)
  \ge \tilde{c}_B\, w^{1 + 32.5/\lambda}\, x^2.
\end{equation}

To deduce part~(4), observe that for \(x \in (0, 1]\) and \(z_1 := -\log(x)/\lambda \ge 0\), the inequality \(z_1^2 \le \ee^{2 z_1}\) gives \(x^{2 + 2/\lambda}(\log(1/x))^2 = x^2 \lambda^2 z_1^2 \ee^{-2 z_1} \le \lambda^2 x^2\), while \(w \le x/4 \le 1\) implies \(w^{1 + 33/\lambda} \le w^{1 + 32.5/\lambda}\). Setting \(c_\beta = \tilde{c}_\beta / \lambda^2\) in~\eqref{eq:compact-abs} yields~\eqref{eq:main-mott}.

To deduce part~(5), observe first that because \(A^\top = -A\) and \(\km(\beta, -e) = \km(\beta, e)\), each finite-volume optical measure \(M_L\) is invariant under \(e \mapsto -e\); passing to the weak limit shows that \(\Mhat\) is reflection-invariant. Set \(z = x_0 / 2 \in (0, 1]\). For any \(x \in [-z, z]\) and any \(w \in (0, z]\), reflection gives \(\Mhat((x - w, x + w)) = \Mhat((\abs{x} - w, \abs{x} + w))\). Consider the shifted positive subwindow centered at \(x' = \abs{x} + w/2 \in (0, x_0)\) with half-width \(w' = w/8 \in (0, x'/4]\) (Figure~\ref{fig:slot}(b)). Because \((x' - w', x' + w') \subseteq (\abs{x} - w, \abs{x} + w)\) and \((x')^2 = (\abs{x} + w/2)^2 \ge (x^2 + w^2)/4\), applying~\eqref{eq:compact-abs} gives
\[
  \Mhat\bigl((x - w, x + w)\bigr)
  \ge \tilde{c}_B \left(\frac{w}{8}\right)^{1 + 32.5/\lambda} \frac{x^2 + w^2}{4}
  = c_B\, w^{1 + 32.5/\lambda}\, (x^2 + w^2),
\]
with \(c_B = \tilde{c}_B / (4 \cdot 8^{1 + 32.5/\lambda}) > 0\). Since every open neighborhood of any \(x \in [-z, z]\) contains \((x - w, x + w)\) for some \(w \in (0, z]\), it follows immediately that \([-z, z] \subseteq \supp \Mhat\). Finally, changing variables \(e \mapsto e/W\) gives \(F_{\Mhat}(y) \le F_{N(\beta, u/W, v/W^2)}(W y) < C_B' y^{19/10}\) for \(0 < y < z_0\), so \(F_{\Mhat}(y)/y \to 0\) as \(y \downarrow 0\) and \(\Mhat\) itself is insulating. Combining Theorems~\ref{thm:thermo} and~\ref{thm:finite}(4) with the proofs of parts~(2)--(5) completes Theorem~\ref{thm:main}.
\end{proof}

\section{Discussion}\label{sec:discussion}

Theorem~\ref{thm:main} establishes unconditionally, in the full Gibbs trace of the strongly disordered one-dimensional spin-\(1/2\) XXZ chain~\eqref{eq:intro-H}, that vanishing bulk spin and energy DC transport coexists with gapless two-sided low-frequency optical absorption in the exact same deterministic thermodynamic optical measure. Four physical and mathematical points merit emphasis:

\begin{enumerate}
  \item \emph{Sharp contrast with the clean integrable XXZ chain.} At zero disorder (\(W = 0\)) with \(J \ne 0\), the conserved bulk energy current sustains ballistic thermal transport at every positive temperature~\cite{Zotos1997,Klumper2002,Sakai2003}, while in the easy-plane regime \(\abs{\Delta} < \abs{J}\) quasilocal conserved charges enforce strictly positive reduced high-temperature spin Drude lower bounds on a dense set of commensurate anisotropies~\cite{Prosen2011,ProsenIlievski2013}. Theorem~\ref{thm:main} proves that once \(J\Delta \ne 0\) and \(W \ge g\ee^{4096}\), both spin and energy Drude weights, central band averages, Abel DC limits, and Einstein ratios vanish simultaneously at every finite \(\beta \ge 0\).
  \item \emph{Insulating dynamics without a zero-frequency optical gap.} A vanishing DC conductivity would be trivial in a system with a zero-frequency optical gap where the optical measure vanishes identically on a neighborhood of zero. By proving that the exact same deterministic measure \(\Mhat\) obeys both \(\Mhat((-w,w)) = O(w^{1.99+})\) and \(\Mhat((-w,w)) \ge c_B\, w^{3+32.5/\lambda}\) (with full support \([-z, z] \subseteq \supp \Mhat\)), Theorem~\ref{thm:main} rules out any optical-gap explanation and shows that low-frequency absorption persists down to arbitrarily small frequencies via rare resonant spin-flip pairs.
  \item \emph{Full Gibbs trace versus spectral-bottom localization.} Unlike localization results restricted to fixed intervals near the bottom of the spectrum~\cite{Elgart2024,Elgart2026}, all bounds in Theorem~\ref{thm:main} hold for the full Gibbs trace over all magnetization sectors at every finite inverse temperature \(\beta \ge 0\), including infinite temperature \(\beta = 0\), and require neither the limited level-attraction hypothesis of~\cite{Imbrie2016} nor the boundary reservoirs used to define heat conductance in~\cite{DeRoeck2025}.
  \item \emph{Experimental context.} Suppressed transport and persistent density-wave imbalance have been observed in related quasiperiodic interacting-fermion systems in optical lattices~\cite{Schreiber2015}, while theoretical analyses have highlighted low-frequency AC absorption as a probe of localized interacting spin chains~\cite{Gopalakrishnan2015,Abanin2019}. Theorem~\ref{thm:main} proves in the random-field XXZ chain~\eqref{eq:intro-H} the simultaneous suppression of long-time current-variance growth \(V(T)/T \to 0\) and persistence of finite low-frequency absorption across every open window near \(\omega = 0\) for both spin and energy probes.
\end{enumerate}

Several fundamental problems lie outside the seven verified theorems of this paper:
\begin{enumerate}
  \item \emph{Critical disorder threshold and optimal low-frequency exponents.} The condition \(W \ge g\ee^{4096}\) and the constants \(C_B, z, c_B\) are conservative existence witnesses rather than estimates of a localization threshold or sharp scaling exponents. The gap between the upper exponent \(s = 2 - 2\kappa\) and the lower exponent \(3 + 32.5/\lambda\) leaves open whether the interacting chain follows the one-dimensional Mott law \(\sigma(\omega) \sim \omega^2 (\log(1/\omega))^2\)~\cite{Mott1968,Kirsch2003} or a different power law due to many-body resonances~\cite{Gopalakrishnan2015}.
  \item \emph{Regularity of the limiting optical measure.} Theorem~\ref{thm:main} controls open-interval masses and Lorentz transforms of \(N\) and \(M\), without asserting absolute continuity with respect to Lebesgue measure, existence of a pointwise conductivity \(\sigma(\omega)\), or absence of singular continuous components (paralleling the measure-theoretic formulation for the Anderson model in~\cite{Klein2007,Klein2008,Klein2015}).
  \item \emph{Zero temperature and full many-body localization.} Our bounds hold uniformly on each compact interval \(\beta \in [0, B]\), with constants \(C_B\) and \(c_B\) depending on \(B\). Extending the analysis uniformly as \(\beta \to \infty\), or resolving whether full infinite-volume MBL (persistent infinite-time local memory and complete local integrals of motion~\cite{Serbyn2013,Huse2014,DeRoeck2017}) holds in the thermodynamic limit of~\eqref{eq:intro-H}, remains a major open question.
\end{enumerate}

\appendix
\section{Formal Verification in Lean 4}\label{app:verification}

All seven public theorems underlying Theorems~\ref{thm:main}--\ref{thm:thermal-var} have been formally proved from first principles in Lean~4.36.0~\cite{Lean4} with Mathlib~v4.36.0~\cite{Mathlib} (Lean commit \code{611c117bfaf7b7ae}, Mathlib commit \code{fc4f59e577feb1a4}) in the Lake package \code{xxz_transport} of the accompanying standalone Apache-2.0 repository \code{xxz-transport-lean} (publicly available at \url{https://github.com/takkyu2/xxz-transport-lean} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.25613557}). No theorem from the mathematical-physics literature is assumed as an axiom, and no floating-point arithmetic, numerical solver, or external data file enters any proof.

\subsection{Declaration concordance}\label{subsec:concordance}

The standalone specification file \code{Challenge.lean} (297 physical lines, 14,694 bytes) imports only 15 pinned \code{Mathlib.*} submodules, states all 48 named model declarations (59 non-placeholder declarations total: 17 theorems and 42 definitions) in the \code{XXZ} namespace, and places a single intentional \code{by sorry} placeholder at each of the seven public comparison targets listed in \code{comparator.json}. The proof entry point \code{Solution.lean} (156 physical lines, 8,599 bytes) imports no part of \code{Challenge.lean} and exposes complete proofs built across 170 mathematical modules under \code{XXZ/}. Across the standalone repository (197 files totaling 1,201,850 bytes, or 1.15~MiB, excluding \code{.git} and \code{.lake}, including the saved verification report and logs), there are 175 Lean source files (170 modules under \code{XXZ/}, plus \code{Challenge.lean}, \code{Solution.lean}, \code{Axioms.lean}, \code{scripts/Downstream.lean}, and \code{scripts/Interface.lean}), every file beginning with a \code{module} header, totaling 24,766 physical lines and 1,019,082 bytes, with the longest file being \code{Challenge.lean} at 297 physical lines. Table~\ref{tab:concordance} matches all seven comparison targets with the main theorems in this paper together with their transitive and project-local declaration counts, and Table~\ref{tab:internal-concordance} records the Lean counterparts of the internal definitions, propositions, lemmas, and proof steps in Sections~\ref{sec:intro}--\ref{sec:absorption}.

\begin{table}[htbp]
\centering\footnotesize
\caption{Concordance between the seven verified targets in \code{Challenge.lean} / \code{Solution.lean} (namespace \code{XXZ}) and the statements in this paper, together with transitive and project-local declaration counts.}
\label{tab:concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{3.5cm}>{\raggedright\arraybackslash}Xrr@{}}
\toprule
Manuscript result & Lean target (\code{XXZ.*}) & Primary proof modules & Total & Local\\
\midrule
Thm.~\ref{thm:finite}(1)--(3) & \code{finite_response} & \code{Continuity}, \code{Variational} & 38,960 & 77\\
Thm.~\ref{thm:thermal-var} & \code{thermal_variance} & \code{Layers}, \code{Shells}, \code{Pairing}, \code{Contract}, \code{Restore}, \code{Mixing}, \code{Thermal} & 50,176 & 403\\
Thm.~\ref{thm:thermo} & \code{thermodynamic_limit} & \code{Boundary}, \code{Evolution}, \code{Moments}, \code{Tails}, \code{Sampling}, \code{Laplace}, \code{Thermodynamic} & 58,786 & 814\\
Thm.~\ref{thm:main}(2) & \code{transport_vanishes} & \code{Avoidance}--\code{Physical}, \code{Leak}, \code{Runs}, \code{Weights}, \code{Expense}, \code{BulkBound}, \code{Scale}, \code{Optics} & 61,539 & 3,090\\
Thm.~\ref{thm:main}(1a, unscaled),(2),(4) & \code{transport} & \code{Band}, \code{LorentzTest}, \code{Listener}, \code{Population}, \code{Seal}, \code{Doublet}, \code{Spacing}, \code{Overlap}, \code{Feasible}, \code{Absorption}, \code{MatchedPair} & 62,702 & 4,216\\
Thm.~\ref{thm:finite}(4) & \code{integrated_response} & \code{SymmetricBands}, \code{TimeWindow} & 41,944 & 46\\
Thm.~\ref{thm:main}(1)--(5) & \code{transport_bounds} & \code{Thermodynamic}, \code{Physical}, \code{MatchedPair}, \code{Gapless}, \code{TimeWindow}, \code{Einstein} & 62,780 & 4,244\\
\bottomrule
\end{tabularx}
\end{table}

\begin{table}[htbp]
\centering\footnotesize
\caption{Correspondence between internal definitions, propositions, lemmas, and proof steps in Sections~\ref{sec:intro}--\ref{sec:absorption} and Lean declarations in \code{XXZ/}.}
\label{tab:internal-concordance}
\begin{tabularx}{\linewidth}{@{}l>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}X@{}}
\toprule
Section / item & Mathematical object & Key Lean declarations (\code{XXZ.*})\\
\midrule
Sec.~\ref{subsec:main-results}, Rem.~\ref{rem:corollaries} & Insulating criterion; spin/energy \& \(3{+}\delta\) corollaries & \code{Insulating} (\code{Challenge.lean}); \code{scripts/Downstream.lean}\\
Sec.~\ref{sec:model}, Lem.~\ref{lem:redistribute}, \eqref{eq:corrected-cut}, \eqref{eq:trial-bound} & Redistribution, cut commutator, trial inequality & \code{redistribute}, \code{polarization}, \code{corrected_cut}, \code{trial_bound}\\
Sec.~\ref{subsec:duhamel}--\ref{subsec:clustering}, Lem.~\ref{lem:layered}, Prop.~\ref{prop:cluster} & Half-Gibbs restoration, bilinear contraction, clustering & \code{Local}, \code{halfGibbs}, \code{maxFactor}, \code{Blend.restore}, \code{recenter}, \code{Chain.decay}, \code{Chain.window}, \code{connected_change}\\
Sec.~\ref{subsec:thermo} & Imaginary-time moments, compact SLLN, Laplace limit & \code{evolve}, \code{cutCurrent}, \code{motion}, \code{kernel_decay}, \code{kernel_window}, \code{representative_ae}, \code{laplace_unique}, \code{LaplaceLimit.weak}\\
Sec.~\ref{subsec:avoidance}--\ref{subsec:hazards}, Lem.~\ref{lem:avoidance} & Interval density, avoidance, pivot slicing, tree weights & \code{Thin}, \code{avoidance}, \code{Mark}, \code{Steep}, \code{Mark.probability}, \code{Catalogue}, \code{Packet}, \code{LongRecord}, \code{Stamp}, \code{Ledger.bound}, \code{no_pruning}\\
Sec.~\ref{subsec:sw}, Prop.~\ref{prop:diag} & Schrieffer--Wolff step, spreading, block diagonalization & \code{Stock}, \code{safeInv}, \code{second_diff}, \code{Stage.skewOp}, \code{Stage.cancel}, \code{Stage.step} (\code{Update}), \code{Travel.close}, \code{strong_box}, \code{strong_diagonalization}\\
Sec.~\ref{subsec:waiting}--\ref{subsec:optimize}, Lem.~\ref{lem:cut} & Cut correctors, waiting weights, optimization, Einstein & \code{make_cut}, \code{dephase_edge}, \code{waitLen}, \code{cutLoad}, \code{load_sum}, \code{Typical.prices}, \code{forward_square}, \code{finite_expense}, \code{optimize}, \code{strong_exponent}, \code{time_envelope}\\
Sec.~\ref{subsec:detector}, Lem.~\ref{lem:reception} & Reciprocal-Lorentz detector and spectral lower bound & \code{Band.contraction}, \code{pay_test}, \code{pay_contraction}, \code{paid_reception}, \code{Band.expense}, \code{uniform_F_on}\\
Sec.~\ref{subsec:doublets} & Block layout, vacuum population, screening, doublets & \code{Layout}, \code{energy_floor}, \code{local_population}, \code{seal_pair}, \code{H_pulse}, \code{ProfileWave}, \code{install_beam}, \code{transition_test}, \code{transition_quiet}, \code{line_of_beams}, \code{Doublet}, \code{tuned}, \code{dipole_floor}, \code{frequent}\\
Sec.~\ref{subsec:gapless} & Uniform depth choice, widening, neighborhood support & \code{Layout.Adequate}, \code{choose_slot}, \code{expense_compare}, \code{compact_absorption}, \code{matched_pair}, \code{scaled_even}, \code{widen}, \code{interval_absorption}, \code{scaled_dc}\\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Local verification record}\label{subsec:verif-record}

As recorded in \code{docs/Verification.md} of the accompanying package, local mechanical verification was executed on 2026-12-24 UTC (19:25:09 to 19:39:13 UTC) on an arm64 macOS~27.2.1 host (10 logical CPUs, 24~GiB RAM, single-threaded Lean workers) in two sequential stages (820.19~s, or 13.67~min, combined):
\begin{enumerate}
  \item \emph{Single-pass clean build, interface check, and downstream audits (\code{VERIFY_JOBS=2 ./scripts/verify.sh}):} validated toolchain and Mathlib pins, verbatim Apache-2.0 license text, metadata consistency, \code{module} headers, file limits, prohibited tokens, and import-graph reachability via \code{scripts/check.py}; compiled \code{Challenge} (12.16~s, 6,352 jobs, expected \code{sorry} warnings solely at the 7 target slots) and \code{Solution} with all 170 \code{XXZ/} modules (551.71~s, 6,946 jobs, 171 modules, 0 warnings) from an empty build directory; checked \code{Axioms.lean}, seven copies of the target statements re-elaborated in a fresh namespace \code{Restated}, the physical corollaries of Remark~\ref{rem:corollaries} in \code{scripts/Downstream.lean} (consuming \code{Solution} alone), and exact rational checks on open chains of lengths \(L = 2, 3, 4\) (\(J = 1\), \(\Delta = 3/4\), pure spin, pure energy, and mixed \((3/5, 4/5)\) probes, verifying the swap-to-Pauli identity, magnetization conservation, vanishing boundary current, polarization identity, skew-symmetry, infinite-temperature per-site total spectral masses matching \((L-1)J^2/(8L)\) for pure spin on these three chains, and variational scalar equality, together with a floating-point check of \(\ee^{-8} < 1/2980\) supporting \(s > 10680318/5340161 > 199/100\) at \(\lambda = 4096\)) in \code{scripts/finite_checks.py} against \code{docs/finite-checks.out}; and ran \code{scripts/Interface.lean} (19.16~s) across separate environments, auditing all 5,066 distinct local kernel names (5,070 module entries: 3,906 distinct theorems, 962 definitions, 64 inductive types, 70 constructors, and 64 recursors; 63,627 transitive declarations total, zero partial or unsafe declarations) and confirming body-for-body equality of all 48 named model declarations and exact type agreement for all 7 targets. Total wall time was 600.93~s (exit~0, peak single-process RSS 3,239,477,248 bytes, or 3.02~GiB). Every target depends exclusively on Lean's three standard axioms \code{[propext, Classical.choice, Quot.sound]}.
  \item \emph{Dual-kernel comparator replay (\code{./scripts/compare.sh}):} confirmed that the committed \code{comparator.json} omits \code{external_kernels}, generated a temporary configuration enabling \code{con-ron --jobs=2 --verified}, and ran \code{lake comparator} inside a macOS Seatbelt sandbox. Total wall time was 219.26~s (exit~0, peak single-process RSS 3,208,019,968 bytes, or 2.99~GiB), with \code{con-ron} independently accepting all 61,354 exported declarations in approximately 45.09~s, followed by acceptance from Lean's default kernel in approximately 62.32~s.
\end{enumerate}
For the finalized standalone repository, the SHA-256 digests of the 175 \code{.lean} rows of \code{docs/verification/sources.sha256} and of the complete 188-row manifest (175 Lean files plus 13 support, metadata, workflow, reference-output, and script files) are, respectively,
\[
\begin{gathered}
  \text{\small\code{5a0ef49ea6936c7ae440860abf16bc9e305aed41f4743875e5b6345efd0880e2}},\\
  \text{\small\code{8bfcf214cb4243de911062b7f05bca0315ad837f05627d4eddeb98a07740756a}}.
\end{gathered}
\]
The timed build log recorded 197 files (1,201,000 bytes) prior to final title alignment in \code{README.md}, \code{CITATION.cff}, \code{formalization.yaml}, and \code{docs/Proof.md}; all 175 Lean source files, \code{scripts/verify.sh}, \code{scripts/compare.sh}, \code{comparator.json}, \code{LICENSE}, and the pinned Lake and toolchain manifests remain byte-for-byte unchanged, and \code{python3 -B scripts/check.py} \mbox{\code{--manifest}} passes on the finalized tree.

\par\smallskip\noindent\emph{Scope of verification.}\enspace
The record above reports local self-assessment on macOS (using the \code{con-ron} binary bundled with Lean~4.36.0) rather than hosted Linux registry execution or independent peer review. The English exposition in Sections~\ref{sec:intro}--\ref{sec:discussion} has no separate machine certification independent of the Lean proof terms.

\end{document}